\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Graphical Zonotopes of Unweighted High-Girth Graphs of Minimum Degree at Least Three or Unweighted Cubic Triangle Expansions Have Smaller Isotropic Constants Than Cubes},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\I}{\mathcal I}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\tr}{tr}

\title[Graphical zonotopes of high girth and triangle expansions]{Graphical Zonotopes of Unweighted High-Girth Graphs of Minimum Degree at Least Three or Unweighted Cubic Triangle Expansions Have Smaller Isotropic Constants Than Cubes}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25694141}{December 27, 2026, 18:30 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/WLXPR.FQMMR}{mathpreprints.org/WLXPR.FQMMR}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We prove the sharp symmetric slicing inequality, with a strict
gain, for the graphical zonotope of every connected simple
unweighted graph of minimum degree at least three and sufficiently
large girth. The girth threshold is absolute, without an upper
degree bound. For simple unweighted cubic graphs girth eleven suffices.
We also prove the inequality for every graph
obtained by replacing each vertex of a connected loopless cubic
multigraph by a triangle, using unit weights. The two arguments
compare closed walks with their lifts to a tree and quantify the
change of covariance under electrical elimination, respectively.
The sharp factor for collapsing a unit triangle with three outgoing
edges of weights at most one, one per corner, is $25/27$.
No positive weighting of a complete graph on at least three
vertices locally maximizes the isotropic constant.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/WLXPR.FQMMR}{mathpreprints.org/WLXPR.FQMMR} and \href{https://github.com/david44hello/paper_graphical_zonotopes_girth_triangles/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-27, 18:30 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25694141}{doi:10.5281/zenodo.25694141} (latest \href{https://doi.org/10.5281/zenodo.25694140}{25694140}) \textperiodcentered{} \href{https://github.com/david44hello/paper_graphical_zonotopes_girth_triangles/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_graphical_zonotopes_girth_triangles/tree/main/lean}}
\setcounter{footnote}{2}

\section{Results}

For a convex body $K$ of dimension $h\ge1$ write $U_K$ for its
uniform probability, $|K|$ for its intrinsic volume, and $L_K$
for its isotropic constant,
\[
 L_K=\frac{(\det\Cov U_K)^{1/(2h)}}{|K|^{1/h}},\qquad
 \I(K)=(\sqrt{12}L_K)^{2h}
       =\frac{12^h\det\Cov U_K}{|K|^2}.
\]
The determinant is on the direction space of the affine hull.
Both quantities are invariant under invertible affine maps.
The sharp symmetric slicing conjecture asks if $\I(K)\le1$ for
every origin-symmetric body~\cite[Conjecture~1]{FMS}. Equality
holds for parallelepipeds. We study the zonotope $Z(G)$ formed
by summing the centered segments with half-generators
$w_{ij}(e_i-e_j)$ over the edges of a graph $G$. A tree gives
a parallelepiped. We work with finite connected loopless graphs
on $n\ge2$ vertices, so $h=n-1$. Unweighted means that every
edge has weight one. Simple graphs have no parallel edges. For a multigraph, cubic means that each
vertex is incident with three edges counted with multiplicity. Girth is the length of a shortest cycle.
A point has volume one. A graph with one vertex has tree sum one.

\begin{itemize}
\item \textbf{Long cycles.} If a simple unweighted graph has
minimum degree at least three and no cycle shorter than an
absolute threshold, then
\[
        \log\I(Z(G))\le -c\sum_{ij\in E(G)}\frac1{d_i d_j}
\]
for an absolute $c>0$, where $d_i$ are the degrees.
Theorem~\ref{thm:mixed} also allows short cycles under a condition
on the return probabilities of the simple random walk. It can
handle a sparse region of large girth joined to a chain of cliques.
\item \textbf{Cubic graphs.} For simple unweighted graphs of
degree three at every vertex, girth at least eleven gives
$\log\I(Z(G))<-n/3000$, and girth at least twelve gives
$\log\I(Z(G))<-n/32$. Theorem~\ref{thm:cubiccount} gives a
sufficient condition on the spanning tree count without any
girth assumption.
\item \textbf{Many triangles.} A simple unweighted cubic graph
with $t$ vertex-disjoint triangles satisfies
$\log\I(Z(G))<.057(n-1)-(.114+\log(27/25))t$. In particular,
$10t\ge3(n-1)$ suffices for $\I(Z(G))<1$. The bound extends
to weighted graphs with the local hypotheses of
Corollary~\ref{cor:many}.
\item \textbf{Weight variation.} No positive weighting of a
complete graph on $n\ge3$ vertices is a local maximum.
For graphs without a cut vertex, Theorem~\ref{thm:vor} gives a
necessary sign at a missing edge when some nonadjacent pair is
joined by three internally vertex-disjoint paths.
\end{itemize}

\paragraph{Relation to earlier work.}
The volume and tree interpretation are classical
\cite[Definition~2.2 and Proposition~2.4]{Post}. We use translated
segments of twice the length in that convention. Our companion
paper~\cite{Companion} treats small maximum two-step return
probability and complete multipartite graphs. In a simple unweighted cubic graph the
two-step probability is always $1/3$. The new arguments distinguish
walks that close also in the covering tree and use a quadratic
term in the determinant to handle vertices of degree three.
We recall the tree and covariance formulas from that paper with
proofs and adapt its path and cut arguments in
Section~\ref{sec:anchormixed}.

Theorem~\ref{thm:collapse} bounds $\I$ for the original graph
by a fixed factor below one times $\I$ for the collapsed graph. To use it for a single round of
triangle expansion we need an upper bound on the initial loss.
We include a proof with explicit constants using the Gaussian
transport method of Kipp and Milman~\cite{KM}. An argument using
only graph estimates suffices for three rounds on a simple cubic
graph. The general weighted graph problem and the sharp symmetric
slicing conjecture remain open here.

\section{Trees, tiles and harmonic measure}\label{sec:trees}

Let $G$ be connected on $n\ge2$ vertices without loops. Each edge
$e$ has a positive weight $w_e$. Parallel edges may be listed
separately. Choose either orientation for each edge and write
$b_e=e_i-e_j$ for its incidence vector. The graphical zonotope is
\[
   Z=Z(G)=\sum_{e}[-w_e b_e,w_e b_e]\subset E=\mathbf1^\perp.
\]
Write $X$ for a uniform point of $Z$ and $C=3\Cov X$. Volumes and
determinants are in $E$ unless otherwise indicated. Let $D$ be the
diagonal matrix of weighted degrees $d_i$, $A$ the weighted adjacency
matrix and $L=D-A$ the Laplacian. For the random walk $P=D^{-1}A$
set
\[
  Q=D^{1/2} P D^{-1/2},\qquad H=I-Q,\qquad
  R_j=\tr Q^j,\quad r_i=(P^2)_{ii},\quad \mu=\max_i r_i .
\]
Use $L^+$ and $H^+$ for the inverses on the respective orthogonal
complements of the nullspaces, extended by zero on the nullspaces.
For edge sets $F$ put $w(F)=\prod_{e\in F}w_e$. Let
$\tau=\sum_T w(T)$, summing over spanning trees, and choose a
random spanning tree $\mathcal T$ with probabilities $w(T)/\tau$.
We include the elementary determinant arguments to fix normalizations.

\begin{lemma}\label{lem:tree}
Every principal cofactor of $L$ is $\tau$. For the matrix $M$ of
columns $\sqrt{w_e}D^{-1/2}b_e$ the matrix $M^\top H^+M$ is an
orthogonal projection and
\[
   \Pr(F\subseteq\mathcal T)=\det(M_F^\top H^+ M_F)
\]
where $M_F$ retains the columns indexed by $F$.
In particular the inclusion probability of $e$ is
$w_e b_e^\top L^+ b_e$.
\end{lemma}
\begin{proof}
Delete any one row of the incidence matrix. Its maximal minors
are zero away from spanning trees by rank and have magnitude one
on trees by leaf elimination. Cauchy--Binet proves the cofactor
formula. Since $MM^\top=H$, the projection assertion follows.
On $(\sqrt{d_i})^\perp$, the squared maximal minors of $M$ are
proportional to tree weights, because the transformation of $E$
onto this subspace is fixed and invertible. Multiply each column
outer product in the sum $MM^\top$ by $1+t_e$ and divide the new
determinant on the subspace by the original. By Cauchy--Binet
the ratio is $\E\prod_{e\in\mathcal T}(1+t_e)$. By the determinant
lemma it equals $\det(I+\operatorname{diag}(t_e)M^\top H^+M)$.
Compare coefficients. The same proof using columns $\sqrt{w_e}b_e$
gives the formula with $L^+$.
\end{proof}

\paragraph{The uniform point.}
Write $x=\sum_e w_e b_e u_e$ with $|u_e|\le1$ and maximize
$\sum_e w_e h_e u_e$ on each fiber for fixed generic $h_e$.
For a spanning tree $T$ interpolate by a vertex potential $p$
with $b_e^\top p=h_e$ on $T$. Fix
$u_e=\operatorname{sign}(h_e-b_e^\top p)$ off $T$, with no ties
by genericity. All free choices of the remaining $u_e$ are
maximizers on their fibers, as seen by subtracting $p^\top x$
from the objective. Each maximizer so obtained is unique on its
fiber by independence of the tree columns.

Conversely almost every $x$ avoids all images of cube faces of
dimension below $n-1$ and all images with nonspanning free columns.
A maximizing vertex on the fiber must then have exactly $n-1$ free
coordinates forming a tree, since a dependence would allow a line
through the vertex. Perturbing one active bound inward while adjusting
the free coordinates forces its stated sign. This proves a tiling.
The Euclidean volume of each tile is $2^{n-1}\sqrt n\,w(T)$ by
the incidence minors, reinstating the deleted row. Hence we may
sample $X$ by choosing $\mathcal T$ and then taking independent
uniform coordinates on $[-1,1]$ on its edges with the other signs
fixed as above. We obtain
\begin{equation}\label{eq:normalization}
 |Z|=2^{n-1}\sqrt n\,\tau,\qquad
 \I(Z)=\frac{\det_E C}{n\tau^2}
      =\frac{\det C_{\widehat i,\widehat i}}{\tau^2}
\end{equation}
for every deleted coordinate $i$, since $C$ has null vector
$\mathbf1$ and rank $n-1$.

\begin{lemma}\label{lem:root}
Given a tree on a nonempty vertex set $S$ with edge set $F$, its
probability of inclusion is $w(F)\det L_{RR}/\tau$, where $R=S^c$.
Conditionally on its inclusion, deleting $F$ gives a forest with
one root from $S$ in each component, sampled proportionally to the
product of edge weights. For $i\in S$ the probability $h(v)$ that
$v$ belongs to the component rooted at $i$ is harmonic on $R$
with boundary values one at $i$ and zero on $S\setminus\{i\}$.
This function minimizes the energy $h^\top Lh$ for its boundary
values, and the minimum is $d_i(1-\sum_j P_{ij}h(j))$.
\end{lemma}
\begin{proof}
Contract $S$ to a single root. Its cofactor counts the weighted
extensions by Lemma~\ref{lem:tree}. Orient the corresponding
forests toward the roots. For $v\in R$, mark a neighbor $u$ with
an incident edge from $v$ and weight the forest by the extra
factor of that edge's weight. If $v$ leads to $i$ and $u$ does not,
replace the outgoing edge of $v$ by the marked edge and mark the
old outgoing edge. This is a weight-preserving bijection to the
opposite case. Summing gives $\sum_u w_{vu}(h(v)-h(u))=0$,
using total weights. The energy assertions follow by expanding
around $h$ and using the harmonic equation.
\end{proof}

\section{The covariance graph and the marginal at a vertex}\label{sec:theta}

We use positive weights and allow parallel edges. Write $X$ for a
uniform point of the graphical zonotope $Z$, $C=3\Cov X$, and $\tau$
for the weighted spanning tree sum. For an edge set $S$ put
$w(S)=\prod_{e\in S} w_e$. Let $T$ be a random spanning tree
with probabilities $w(T)/\tau$ and put $\delta_e=\Pr(e\notin T)$.

A theta consists of three edge-disjoint and internally vertex-disjoint
paths with the same two distinct endpoints. A path may be a single
edge. For distinct vertices $i,j$ let $\Theta_{ij}$ be the sum of
$w(S)$ over connected spanning subgraphs $S$ consisting of a theta
with endpoints $i,j$ and trees attached to it at single vertices.
Each edge set is counted once.

\begin{theorem}\label{thm:theta}
The matrix $C$ is a graph Laplacian. Its conductance between $i,j$ is
\begin{equation}\label{eq:theta}
          c_{ij}=-C_{ij}=\sum_{e\text{ joining }i,j}
                    w_e^2(1+2\delta_e)+\frac{6\Theta_{ij}}{\tau}.
\end{equation}
In particular all distinct coordinates have nonpositive covariance,
and $\I(Z)=\tau(c)/\tau^2$, where $\tau(c)$ is the spanning tree
sum with conductances $c_{ij}$.
\end{theorem}

\begin{proof}
Use the tiling with basis $T$. For each oriented edge $e=ij$ write
$b_e=e_i-e_j$ and take objective coefficient $w_e h_e$, with the
$h_e$ generic. Interpolation on the tree assigns vertex potentials
satisfying $p_i-p_j=h_e$ on tree edges. Each omitted edge has fixed
sign $\sigma_e=\operatorname{sign}(h_e-p_i+p_j)$. The free coordinates
are independent uniforms on $[-1,1]$. The terms in $3\E XX^\top$
from a single edge therefore contribute
$w_e^2(1+2\delta_e)b_e b_e^\top$.

Group the cross terms from distinct omitted edges $e,f$ by
$S=T\cup\{e,f\}$. For each unordered pair the contribution is
\[
       \frac{3w(S)}{\tau}\sigma_e\sigma_f
                 (b_e b_f^\top+b_f b_e^\top).
\]
The paths in $T$ joining the endpoints of the two omitted edges
intersect in at most one path. If they have no edge in common, the
two resulting cycles are edge-disjoint and meet in at most one
vertex. Otherwise their union with $e,f$ is a theta. In each case
the remaining edges of $S$ are bridges. We may orient the edges
as convenient for each $S$, reversing $h_e$ with its edge.

For two edge-disjoint cycles orient each consistently. A spanning
tree in $S$ omits one edge of each cycle. On each omitted edge the
sign is that of the sum of the $h_e$ around its cycle, independent
of the location of the omission. Thus the sum vanishes since the
incidence vectors telescope around each cycle.

For a theta orient the three paths from $i$ to $j$ and let
$H_1,H_2,H_3$ be the sums of the $h_e$ on them. Each spanning
tree in $S$ keeps one path intact and omits one edge of each of
the others. If path $l$ is intact then $p_i-p_j=H_l$. The sign on
the omitted edge of path $r$ is $\operatorname{sign}(H_r-H_l)$.
The three sums are distinct by genericity. Summing the incidence
vectors over the possible omissions on a broken path gives $e_i-e_j$.
The products of the two signs for the three choices of intact path
are positive, negative and positive in increasing order of $H_l$.
Thus the total contribution from $S$ is
\[
                   \frac{6w(S)}\tau(e_i-e_j)(e_i-e_j)^\top .
\]
This proves \eqref{eq:theta}. The determinant assertion follows
from the Laplacian cofactor formula applied to $C$.
\end{proof}

\begin{proposition}\label{prop:marginal}
Fix a vertex $i$. Sample $T$ and let $\mathcal F$ be the components
of $T-i$. For $A\in\mathcal F$, let $w(i,A)$ be the sum of weights
of all edges of the original graph from $i$ to $A$.
For this fixed vertex, the marginal law of $X_i$ is obtained by taking, given $\mathcal F$, a sum
of independent centered uniforms with half-lengths $w(i,A)$.
In particular for $d_i$ the weighted degree,
\begin{equation}\label{eq:vertex}
  C_{ii}=\E_T\sum_{A\in\mathcal F} w(i,A)^2,\qquad
  b_i=1-\frac{C_{ii}}{d_i^2}
     =\Pr\{i\text{ lies on the path from }j\text{ to }k\text{ in }T\},
\end{equation}
where $j,k$ are sampled independently of each other and of $T$
from the walk transition probabilities at $i$.
\end{proposition}

\begin{proof}
Orient the incident edges out of $i$ and choose distinct $h_e$ on
them. Take all remaining $h_e$ generically small enough that the
absolute value of any tree path sum avoiding $i$ is smaller than
every positive gap between the chosen values. This choice is possible
by finiteness. Given the forest $T-i$, each component independently
chooses one edge to $i$ with probability proportional to its weight.
The sign of each other edge from $i$ to this component is determined
by comparing its $h_e$ to that of the chosen edge, since the remaining
path sum cannot reverse the comparison. As the choice ranges over
the edges in order of $h_e$, the intervals for this component's
contribution tile $[-w(i,A),w(i,A)]$. Indeed each interval has
half-length the chosen weight and center the sum of the weights above
it minus the sum below it. The probabilities are proportional to
the lengths. This proves the law and the second moment formula.
The two sampled neighbors have a path through $i$ precisely when
they are in different components, which gives the last identity.
\end{proof}

\section{A spanning tree criterion for cubic graphs}\label{sec:cubiccount}

Throughout this and the next section $G$ is a connected simple cubic
graph on $n$ vertices with all edge weights one. Write $\tau$ for its
number of spanning trees. Let $v_i=C_{ii}$ and $c_{ij}=-C_{ij}$ for
$i\ne j$, where $C=3\Cov(U_Z)$ is the covariance Laplacian of
\eqref{eq:theta}. Its conductances have spanning tree sum $\tau(c)$.
Put
\[
                        A_*=\frac72(25/21)^{3/2}.
\]

\begin{theorem}\label{thm:cubiccount}
For every such graph, $\tau(c)<A_*^n$. In particular
$\tau^{1/n}\ge\sqrt{A_*}$ implies $\I(Z)<1$.
\end{theorem}

The implication follows from $\I(Z)=\tau(c)/\tau^2$ by
Theorem~\ref{thm:theta}. We will bound the covariance determinant
using two averages and a count of walks lifted from the infinite
cubic tree.

\subsection*{Two averaged logarithms}

Let $t_e$ be the probability that edge $e$ belongs to a uniform
spanning tree. Write
\[
  u_e=t_e-2/3,\qquad x_i=\sum_{e\ni i}u_e,\qquad
                    w_i=\sum_{e\ni i}(u_e-x_i/3)^2.
\]
We have $1/2\le t_e\le1$. Indeed for $e=ij$, Lemma~\ref{lem:tree}
and completion of the square give
$t_e=\max_y(2(y_i-y_j)-y^\top Ly)$. Test at $y_i=1/4$,
$y_j=-1/4$, zero elsewhere. Thus $-1/2\le x_i\le1$. Denote averages
over the vertices and the original edges by $\langle\cdot\rangle_V$
and $\langle\cdot\rangle_E$. Since $\sum_e t_e=n-1$,
\[
              \langle u\rangle_E=-2/(3n),\qquad
              \langle x\rangle_V=-2/n .
\]

Orient the edges at vertex $i$ outwards. The principal block on these
edges of the projection in Lemma~\ref{lem:tree} has eigenvalues
$1,\alpha,\beta$ in $[0,1]$. The constant vector on the star extended
by zero is in the incidence row space, giving the eigenvalue one.
The tree degree $K$ at $i$ has the law of one plus independent
Bernoulli variables of parameters $\alpha,\beta$, since its generating
polynomial is $s(1-\alpha+s\alpha)(1-\beta+s\beta)$ by the inclusion
minors. Comparing traces gives $\alpha+\beta=1+x_i$.

Subtract from this block the orthogonal projection onto constants
and $(\alpha+\beta)/2$ times the complementary projection. The
resulting matrix kills constants and has diagonal entries
$u_e-x_i/3$ of sum zero. Each off-diagonal entry equals the
opposite diagonal entry, by the row sums. Its squared Frobenius
norm is therefore $3w_i=(\alpha-\beta)^2/2$.
In \eqref{eq:vertex} the sum of squared branch sizes is $9,5,3$
for $K=1,2,3$ respectively. Thus
\begin{equation}\label{eq:cubicvariance}
 v_i=9-4(\alpha+\beta)+2\alpha\beta
       =11/2-3x_i+x_i^2/2-3w_i .
\end{equation}

Define $T=\langle\log v_i\rangle_V$ and
$H_0=\langle\log(3-2t_e)\rangle_E$. We claim
\begin{align}
 T&\le \log(11/2)+\frac{12}{11n}
       -\left\langle\frac{x_i^2}{20}+\frac8{19}w_i\right\rangle_V,
                                      \label{eq:cubicvlog}\\
 H_0&\ge \log(5/3)+\frac4{5n}-\langle u_e^2\rangle_E .
                                      \label{eq:cubicelog}
\end{align}
Indeed $11/2-3x+x^2/2\le57/8$ on $[-1/2,1]$, and the derivative of
$\log((11-6x+x^2)/11)+6x/11+x^2/20$ is
\[
                 \frac{x(11x^2-6x-19)}{110(11-6x+x^2)}.
\]
Thus the maximum is zero at zero. Apply $\log(1-y)\le-y$ to the
remaining decrement in \eqref{eq:cubicvariance}. For
\eqref{eq:cubicelog}, $\log(1-6u/5)+6u/5+u^2\ge0$ on $[-1/6,1/3]$
by differentiation and the endpoint inequality $\log(5/3)<23/45$.
The latter follows by summing the first two terms of the series
$2\sum_{j\ge0}(1/4)^{2j+1}/(2j+1)$ and bounding the remaining
denominators below by five.

As $\langle u_e^2\rangle_E=\langle x_i^2/9+w_i/3\rangle_V$,
for every $0\le\gamma\le4/7$ these bounds give
\begin{equation}\label{eq:cubictangent}
 (1+\gamma)(T-\log(11/2))-\gamma(H_0-\log(5/3))
                       \le \frac{44}{35n}.
\end{equation}
Indeed $\gamma/(1+\gamma)\le4/11$, $1/20>4/99$ and $8/19>4/33$.
The constant follows by setting $\gamma=4/7$ in the linear error.

\subsection*{Walks on the cubic tree}

Set $M_{ij}=c_{ij}/\sqrt{v_i v_j}$ off the diagonal and $M_{ii}=0$,
using all edges of the covariance graph. This is its symmetric
normalized adjacency, with a simple eigenvalue one. The product of
the nonzero eigenvalues of $I-M$ is $\tau(c)\sum_i v_i/\prod_i v_i$
by summing principal cofactors. Truncate the series for
$\log(1-\lambda)$ at odd order $m+1$, where $m$ is positive and
even. Its remainder is nonpositive on $[-1,1)$ by the alternating
series on the negative half and termwise signs on the positive half.
Summing over all eigenvalues except one gives
\begin{equation}\label{eq:cubictrace}
 \log\tau(c)\le nT-\log\sum_i v_i + H_{m+1}
         -\sum_{a=1}^{m+1}\frac{\tr M^a}a,\qquad
                       H_j=\sum_{a=1}^j 1/a .
\end{equation}

Let $N_a$ count closed walks of length $a$ from the root in the
infinite cubic tree. For each vertex of $G$ the walks from that
vertex reducing to the empty walk by cancellation of successive
reversed edges are exactly the projections of these $N_a$ walks.
Indeed the covering tree may be constructed from the paths without
immediate reversals starting at that vertex, joined to their one-step
extensions. The lift of a walk then ends at its reduced path.

Over the $nN_a$ projected walks, when this number is positive, each
specified step position is uniform on the directed edges.
To see this, choose a tree walk uniformly and label the abstract
tree as a cover, taking a uniform vertex for the root, its three
neighbors in random order, and the two children of each further
vertex in independent random order among the available labels.
Every such labeling gives a bijection of walks at the root.
Every specified parent-child edge is uniform on directed edges by
induction on depth using the two nonbacktracking choices. The same
holds for its reverse.

By \eqref{eq:theta}, $c_{ij}\ge3-2t_e$ for each original edge
$e=ij$. Thus the arithmetic-geometric mean inequality on the
products of entries of $M$ along these walks gives
\[
                   \tr M^a\ge nN_a\exp(a(H_0-T)).
\]
All other products are nonnegative. Put
\[
 \phi_m(q)=\sum_{a=1}^m N_a q^a/a,\qquad
 \phi(q)=\sum_{a\ge1}N_a q^a/a,\qquad q_0=\frac{5/3}{11/2}=\frac{10}{33}.
\]
The odd coefficients vanish. For $0\le q<1/\sqrt8$ the generating
function $f$ counting paths up to their first arrival at a prescribed
parent satisfies $f=q/(1-2qf)$ by decomposition into excursions.
Take the smaller solution for $q>0$, analytic at zero with $f(0)=0$.
The full return series including the empty walk is $1/(1-3q f)$
by the three choices at the root. These expansions converge in
the stated range by the explicit quadratic solution. Hence
\begin{equation}\label{eq:cubictree}
 q\phi'(q)=\frac{3q f}{1-3q f},\qquad
             -\phi(q)=\log(1-3q f)-\frac32\log(1-f^2).
\end{equation}
The second identity follows by differentiation since
$f/(1-f^2)=q/(1-3q f)$. At $q=q_0$ we have $f=2/5$ and
$q_0\phi'(q_0)=4/7$.

\begin{proof}[Proof of Theorem~\ref{thm:cubiccount}]
In \eqref{eq:cubictrace} the subtracted sum is at least
$n\phi_m(\exp(H_0-T))$. Bound the convex function $\phi_m(e^x)$
below by its tangent at $\log q_0$ of slope
$\gamma_m=\sum_{a=1}^m N_a q_0^a\le4/7$. Using \eqref{eq:cubictangent}
and $\sum_i v_i\ge2\sum_e(3-2t_e)=5n+4$ gives
\[
 \log\tau(c)\le n(\log(11/2)-\phi_m(q_0))
                   +44/35+H_{m+1}-\log(5n+4).
\]
By \eqref{eq:cubictree}, $\log(11/2)-\phi(q_0)=\log A_*$. The
first omitted even length is $m+2$. Thus
\begin{equation}\label{eq:cubicend}
 \log\tau(c)-n\log A_*\le
    44/35+H_{m+1}-\log(5n+4)+\frac{n}{m+2}(4/7-\gamma_m).
\end{equation}

For $n\ge8$ take the largest even $m\le n/2$.
The counts $N_2,N_4,N_6$ are $3,15,87$ by the return series.
Thus $4/7-\gamma_4<.170$ and $4/7-\gamma_6<.103$.
For $n\ge12$, $m\ge6$ and
$H_{m+1}-\log m\le H_7-\log6<.81$ by monotonicity.
The bound in \eqref{eq:cubicend} is then below
$44/35+.81-\log10+2(.103)<0$. For $n=8,10$ the respective
bounds $44/35+H_5-\log44+8(.170)/6$ and
$44/35+H_5-\log54+10(.170)/6$ are negative as well.
Here $\log6>1.79$, $\log10>2.30$, $\log44>3.78$, $\log54>3.98$
follow by writing each argument as a power of two times a number
in $[1,2)$ and keeping the first four terms of
$2\sum_{j\ge0}((x-1)/(x+1))^{2j+1}/(2j+1)$ for each logarithm.

For $n=4,6$, apply the arithmetic-geometric mean inequality to the
positive eigenvalues of $C$ with $\sum_i v_i\le57n/8$. This gives
\[
        \tau(c)\le \frac1n\left(\frac{57n}{8(n-1)}\right)^{n-1}
                      <(9/2)^n<A_*^n .
\]
As $n$ is even, this concludes the proof.
\end{proof}

\section{Cubic graphs of girth at least eleven}\label{sec:cubicgirth}

\begin{theorem}\label{thm:cubicgirth}
Let $G$ be a connected simple unweighted cubic graph of girth
at least $g$, where $g$ is eleven or twelve. Then
\begin{equation}\label{eq:cubictau}
  \frac{\log\tau}n>\log(4/\sqrt3)-\frac{\log K_0}{b},\qquad
                         \log\I(Z)<-\eta n,
\end{equation}
with the following constants.
\[
\begin{array}{c|r|r|r}
 g & b & K_0 & \eta\\ \hline
 11&94&1760&1/3000\\
 12&126&2800&1/32
\end{array}
\]
\end{theorem}

To apply Theorem~\ref{thm:cubiccount} we need a lower bound on
the number of spanning trees. We use the first $g-1$ moments of
normalized adjacency and estimate the logarithmic remainder by
counting forests with prescribed roots.

\subsection*{A polynomial at the spectral endpoint}

Let $Q$ be the adjacency matrix divided by three, with eigenvalues
$1=\lambda_1>\lambda_2\ge\cdots\ge\lambda_n$. Put
$\gamma_j=1-\lambda_{j+1}$ for $1\le j<n$.
Use a probability measure $\nu$ with moments
$\int x^a\,d\nu=N_a/3^a$, taking $N_0=1$, supported on
$[-2\sqrt2/3,2\sqrt2/3]$. For existence, restrict the normalized
adjacency of the infinite cubic tree to finite balls, retaining
edge entries $1/3$. Take a subsequential weak limit of their
spectral measures at the root, which assign to each eigenvalue
the squared length of the projection of the root vector onto its
eigenspace. Each fixed moment stabilizes by counting walks.
For the support, on edges directed from parent $v$ to child $w$,
sum $2|h_v h_w|\le h_v^2/\sqrt2+\sqrt2 h_w^2$ over the tree for
a finitely supported vector $h$. Each nonroot receives coefficient
$2\sqrt2$ and the root receives $3/\sqrt2$. This proves the norm
bound after division by three.

Every closed walk of length less than $g$ in $G$ reduces to the
empty walk, since otherwise the reduction contains a shorter cycle
than the girth. Thus the mean of each polynomial of degree less
than $g$ on the $\lambda_i$ agrees with its integral against $\nu$.
Put $F(x)=-\log(1-x)$. By \eqref{eq:cubictree} at $q=1/3$ and
$f=1/2$, with termwise integration justified by the support,
\begin{equation}\label{eq:cubicaverage}
           \int F\,d\nu=\phi(1/3)=\log3-\log(4/\sqrt3).
\end{equation}

Define
\[
 J(x)=243x^5-216x^3+36x,\qquad K(x)=J(x)+81x^4-54x^2+4 ,
\]
and set
\[
 B(x)=
 \begin{cases}
      (K(x)/94)^2 & g=11,\\
      ((1+x)/2)(J(x)/63)^2 & g=12.
 \end{cases}
\]
The entries of $J(Q)$ count walks without immediate reversals of
lengths $1,3,5$ together, and those of $K(Q)$ count all such walks
of lengths zero through five. Indeed the counting polynomials start
with $P_0=1,P_1=3x,P_2=9x^2-3$ and obey
$P_{a+1}=3xP_a-2P_{a-1}$ for $a\ge2$, by subtracting forbidden
last steps. Summing gives the displayed polynomials.
The two symmetric matrices have nonnegative entries with row sums
$3+12+48=63$ and $63+1+6+24=94$ respectively. Thus
$0\le B(\lambda_i)\le1$ and $B(1)=1$. On the tree the endpoints
are distinct, giving $\int J^2\,d\nu=63$, $\int K^2\,d\nu=94$,
and $\int xJ^2\,d\nu=0$ by bipartiteness. Consequently
\begin{equation}\label{eq:cubicmass}
            \sum_i B(\lambda_i)=n\int B\,d\nu=n/b=:M_0\ge1 .
\end{equation}

Consider the polynomial of degree at most $g-2$
\[
   P_*(x)=\int_1^\infty
     \left(\frac{B(t)-B(x)}{(t-x)B(t)}-\frac1t\right)\,dt .
\]
The difference quotient has a removable singularity. The
subtraction cancels the leading $1/t$ term at infinity so all
coefficients are integrable. For $u\ge0$ both $K(1+u)/94$ and
$J(1+u)/63$ are at least $(1+4.3u)^2$. Indeed the coefficients
of $u,u^2$ in the numerators are $819,2214$ and $603,1782$
respectively, with all higher coefficients positive.
Hence $B(1+u)\ge(1+4.3u)^4$. At the endpoint this gives
\begin{equation}\label{eq:cubicendpoint}
 P_*(1)\ge
 \int_0^\infty\left(\frac{1-(1+4.3u)^{-2}}u-\frac1{1+u}\right)\,du
                     =1+\log(4.3).
\end{equation}
For $-1\le x<1$, integrating $(t-x)^{-1}-1/t$ and changing
variables by $v=4.3(t-1)$ gives
\begin{equation}\label{eq:cubicremainder}
 0\le F(x)-P_*(x)=B(x)\int_1^\infty\frac{dt}{B(t)(t-x)}
                \le B(x)I(4.3(1-x)),
\end{equation}
where $I(y)=\int_0^\infty (1+v)^{-4}(v+y)^{-1}\,dv$.
We use
\begin{equation}\label{eq:cubickernel}
                 \exp I(4.3\gamma)\le 85+.04/\gamma
                  \qquad(\gamma>0).
\end{equation}
Indeed $I(y)$ decreases and $I(y)+\log y$ increases by
differentiation since $\int_0^\infty(v+y)^{-2}\,dv=1/y$.
At $y=1/500$ put $z=1-y$. Substitution $s=1/(1+v)$ gives
\[
 I(y)+\log y
  =\frac{(1-z^4)\log500-z-z^2/2-z^3/3}{z^4}
  <.008\cdot6.3-1.827<-1.776.
\]
Hence $y\exp I(y)<.17$ there. For smaller $y$ use this last bound,
and for larger $y$ use $\exp I(y)<85$. This proves
\eqref{eq:cubickernel}.

\subsection*{A bound from rooted forests}

Write $e_l$ for the elementary symmetric sum of order $l$ in the
$n-1$ numbers $1/\gamma_j$. Set $D_0=21$ for $g=11$ and $D_0=25$
for $g=12$. For $1\le l\le M_0$ we claim
\begin{equation}\label{eq:cubicforest}
         e_l\le \frac{1}{l+1}
             \left(3\mathrm e^2 b D_0(M_0/l)^2\right)^l .
\end{equation}
For a vertex set $S$ of size $l+1$ let $R=S^c$. Expanding
$\det(L+t I)$ in two ways and taking the ratio of coefficients
of $t^{l+1}$ and $t$ gives
\[
                 e_l=\frac{3^l}{n}\sum_{|S|=l+1}\frac{\det L_{RR}}\tau
\]
since $L=3(I-Q)$. Ground one vertex in $S$. By the Schur
complement the ratio in this sum is the determinant of the principal
block on the other $l$ marked vertices of the inverse grounded
Laplacian. It can only increase upon discarding edges down to a
spanning tree by positive definite ordering.

We choose that tree so that its minimal subtree joining $S$ has
at most $D_0M_0$ edges. Start with one center. While possible,
add a center at distance exactly eleven from the previous set
of centers, joining it to that set by a path of length eleven.
The radius-five balls about the centers are disjoint and each has
94 vertices, since two distinct walks of lengths at most five
without immediate reversals from the same vertex to another would
produce a cycle of length at most ten, and an edge between two
boundary vertices does not identify vertices of the ball. There are at most $n/94$
centers and when the procedure stops, every vertex is within ten
steps of a center by connectivity. Add paths to the $l+1$ marked
vertices. The resulting connected subgraph has at most
\[
            11(n/94-1)+10(l+1)\le D_0 M_0
\]
edges in either case. Take a tree on its vertices and extend it
to a spanning tree of $G$.

On this tree the determinant ratio counts ways to cut $l$ edges
leaving exactly one mark in each component, by the cofactor after
identifying the marks. All these edges lie in the connecting subtree,
since otherwise a component would have no mark. The count is thus
at most $(\mathrm e D_0 M_0/l)^l$. Using
$\binom n{l+1}/n\le(\mathrm e n/l)^l/(l+1)$ proves
\eqref{eq:cubicforest}.

\begin{proof}[Proof of Theorem~\ref{thm:cubicgirth}]
In both cases $.04\cdot3\mathrm e^2 b D_0<K_0$.
For an integer $0\le k\le M_0$, expansion gives
\begin{align*}
 \prod_{j=1}^k(85+.04/\gamma_j)
 &\le \sum_{l=0}^k85^{k-l}(.04)^l e_l\\
 &\le\frac{K_0^k\exp(2(M_0-k))}{k+1}
       \sum_{l=0}^k(k+1-l)(85\mathrm e^2/K_0)^{k-l}\\
 &\le\frac{3 K_0^k\exp(2(M_0-k))}{k+1}.
\end{align*}
Here we used \eqref{eq:cubicforest},
$(M_0/l)^{2l}\le\exp(2(M_0-l))$ for positive $l$,
$(k+1)/(l+1)\le k+1-l$ and $85\mathrm e^2/K_0<.36$.
The term at zero uses $e_0=1$ directly.

By \eqref{eq:cubicmass}, \eqref{eq:cubicremainder} and
\eqref{eq:cubickernel}, to bound the sum of the remainders for
$i\ge2$ it suffices to put weights at most one of total $M_0-1$
on the largest entries of the nonincreasing list
$\log(85+.04/\gamma_j)$. Fill them in order with a fractional
last weight as necessary. This linearly interpolates the two
partial sums at the floor and ceiling of $M_0-1$. For both indices
$k\le M_0$ and $k+1\ge M_0/2$. Taking logarithms in the product
bound therefore gives
\[
 \sum_{i\ge2}(F-P_*)(\lambda_i)
   \le M_0\log K_0+\log\left(\frac{6\mathrm e^2}{K_0 M_0}\right).
\]
The cofactor formula and moment identity give
\begin{align*}
 \log\tau&=n\log3-\log(3n)-\sum_{i\ge2} F(\lambda_i),\\
 \sum_{i\ge2}P_*(\lambda_i)&=n\int P_*\,d\nu-P_*(1)
                    \le n\int F\,d\nu-P_*(1).
\end{align*}
Since $P_*(1)\ge1+\log(4.3)>\log(18 b\mathrm e^2/K_0)$
by \eqref{eq:cubicendpoint}, substitution of \eqref{eq:cubicaverage}
proves the first part of \eqref{eq:cubictau}.

Finally
\[
 \log(4/\sqrt3)-\tfrac12\log A_*=\tfrac14\log(21504/15625)>.0798
\]
using $\log x\ge2(v+v^3/3)$ for $x\ge1$, $v=(x-1)/(x+1)$.
Since $\log1760<7.48$ and $\log2800<7.94$, the claimed bounds
on $\log\I(Z)$ follow from Theorem~\ref{thm:cubiccount}.
For the decimal estimates above, $\mathrm e^2<7.4$ by Taylor
through order ten with a geometric tail. The exponential lower
bounds at $6.3,1.776,7.48,7.94$ follow from the positive Taylor
sums through order 25.
\end{proof}

\section{Eliminating a vertex of degree three}\label{sec:threestar}

Write $\I(G)$ for $\I(Z(G))$. In a connected weighted graph $G$,
suppose $o$ has exactly three incident edges, all of unit weight,
to three distinct neighbors called terminals $1,2,3$. Write $G'$
for the graph obtained by deleting $o$ and adding a triangle on
the terminals with edge weights $1/3$. Keep parallel edges separate.
This is electrical elimination of $o$, since it takes the Schur
complement of the graph Laplacian at $o$. In particular the tree
sums satisfy $\tau=3\tau'$ and the electrical resistances between
retained vertices are unchanged. Here the resistance $R_L(i,j)$
is the inverse Laplacian quadratic form at $e_i-e_j$.

\begin{theorem}\label{thm:threestar}
There are absolute constants $\epsilon,\eta>0$ with the following
property. In a connected simple unweighted triangle-free cubic
graph $G$, let $A$ be any independent set of vertices at which
the expected degree in a uniform spanning tree is at most
$2+\epsilon$. Eliminating all vertices of $A$ as above gives a
weighted graph $H$ with
\[
                       \I(G)\le e^{-\eta |A|}\I(H).
\]
One can take $|A|\ge \epsilon n/(4(1+\epsilon))$.
\end{theorem}

The graph $H$ need not be cubic. The proof uses the change of
covariance under elimination and two estimates on the fibers of
the resulting zonotope. We will also use the covariance identity
in the opposite direction in Section~\ref{sec:collapse}.

\subsection*{The covariance identity}

Use distinct indices $i,j,k$ from $\{1,2,3\}$ and write $b_i=e_j-e_k$
with either orientation. In the weighted spanning tree of $G'$
put $h_i=\Pr(\text{new edge opposite }i\text{ is included})$.
Define
\[
 h_i=R_L(j,k)/3,\qquad q=\sum_i h_i,\qquad z_i=h_i/q,\qquad
 U=\tfrac34\Big(1-2\sum_i z_i^2\Big),
\]
where the equality for $h_i$ follows from Lemma~\ref{lem:tree}.
Write $u,p$ for the probabilities of using two and zero of the
new edges, respectively. By the inclusion minors, the probability
of including any specified pair of new edges is
$h_i h_j-(h_i+h_j-h_k)^2/4$, using polarization for the mixed entry.
This value is the same for all three pairs. Thus
\[
                     u=q^2 U,\qquad p=1-q+u .
\]

Removing $o$ from a spanning tree of $G$ gives a forest with one,
two or three components, each meeting the terminals. For a given
such forest the sums of extension weights in $G$ are $3,2,1$,
respectively. In $G'$ the corresponding sums using the new edges
are $1,2/3,1/3$. The forest laws therefore agree. The probabilities
of three and one components are $u,p$. Write $v_i$ for the
probability of two components with $i$ separated from the other
two terminals. By counting the choices of extension,
\begin{align}
 \E\deg_T(o)&=1+q,\qquad
 h_i=\tfrac12\sum_{j\ne i}v_j+\tfrac23u,\qquad
 v_i=q-\tfrac23u-2h_i, \notag\\
 t_i&=\Pr(oi\in T)=p/3+v_i+\tfrac12\sum_{j\ne i}v_j+u
                   =\tfrac{1+2q}3-h_i .\label{eq:threestarprob}
\end{align}
Here $T$ is the weighted random spanning tree of $G$.

Let $C,C'$ be three times the respective covariance matrices.
For potentials $y$ on the retained vertices let $Py$ extend them
with $y_o=\bar y=(y_1+y_2+y_3)/3$.
\begin{lemma}\label{lem:threecov}
One has
\begin{equation}\label{eq:threecov}
 C_{oo}=9-4q+2u,\qquad
 P^\top C P=C'+\tfrac19\sum_i W_i b_i b_i^\top,\qquad W_i=2-q+2h_i .
\end{equation}
\end{lemma}
\begin{proof}
For the first assertion apply \eqref{eq:vertex}. The squared branch
sizes sum to $9,5,3$ for the three possible numbers of components.

For the second, in \eqref{eq:theta} the individual edge terms
outside the star agree by the common forest law. Group connected
spanning edge sets with two more edges than a tree according to
the edges used outside the star. Count each with its weight divided
by the corresponding tree sum. In $G$ let $l=1,2,3$ be the degree
of $o$ in such a set. Contract a uniformly chosen one of these
$l$ edges. This produces the sets in $G'$ using at most two new
edges with their correct normalized weights. Indeed, for $l=1$
there are three original choices with the same image. For $l=2$
the two choices of contraction give the same edge of weight $1/3$.
For $l=3$ each contraction gives a different two-edge tree of weight
$1/9$. Every image of each type arises this way, as is seen by
replacing the new edges by their corresponding star.

Give each set the quadratic form six times the squared potential
difference of the theta endpoints, with zero for a set having no
theta. Contracting an edge in an attached tree or along an arm
preserves the endpoints up to identification. If they coalesce
the two cycles meet at only one vertex, and both the new form and
the identified difference are zero. Two edge-disjoint cycles stay
edge-disjoint under the contraction and cannot create a theta.
Thus the image form is the original form evaluated with $y_o$
equal to the value at the selected neighbor. This can differ
from evaluation at $\bar y$ only for a theta with endpoint $o$.
Such a set consists exactly of an outside spanning tree and all
three star edges, the other endpoint being the common meeting
point of the three terminal paths in the tree. The total normalized
weight times six is $2p$. Consequently the contraction average adds
\[
                      \frac{2p}3\sum_i(y_i-\bar y)^2
                       =\frac{2p}9\sum_i(b_i^\top y)^2 .
\]

One further contribution in $G'$ uses the entire triangle.
For a theta the outside edges must be a two-component forest
with $i$ separate and $j,k$ together. The outside path from
$j$ to $k$ gives the third arm between them. An outside cycle
would be edge-disjoint from the triangle. The coefficient at
this pair is $6(1/3)^3(3v_i/2)=v_i/3$.

Finally the single-edge terms of the star give
$\sum_i s_i(y_i-\bar y)^2$ with $s_i=3-2t_i$. The individual new
edge opposite $i$ contributes coefficient $(3-2h_i)/9$. Thus
the coefficient of $(b_i^\top y)^2$ in the difference, multiplied
by nine, is
\[
             3(s_j+s_k)-\sum_l s_l-2p-3v_i-(3-2h_i)=2-q+2h_i ,
\]
by \eqref{eq:threestarprob}.
\end{proof}

\subsection*{Chords and planar fibers}

Ground any one retained vertex, deleting its entry also in each
$b_i$. We take inverses in these coordinates. Set
\[
 d_i=\frac{b_i^\top (C')^{-1}b_i}{9q^2},\qquad
 D(d)=\frac{(\sum_i d_i)^2}4-\frac{\sum_i d_i^2}2 .
\]
The $d_i$ here are local variables for this section.
We claim
\begin{equation}\label{eq:threebounds}
 0\le d_i\le z_i^2,\qquad d_3\le d_1+d_2,\qquad
 0\le D(d)\le\frac{\pi^2}{81}U^2 .
\end{equation}

For any pair of vertices with difference vector $b$ and
resistance $R$ in the graph $G'$, one has
\begin{equation}\label{eq:chordres}
                         b^\top(C')^{-1}b\le R^2 .
\end{equation}
Indeed the chord parallel to $b$ has mean half-length $1/R$
in units of $b$ under uniform projection measure. Adding a segment
of half-length $a$ in this direction changes volume by a factor
$1+aR$ by the tree formula and the determinant lemma. A linear
functional of slope one on such chords has three times its
variance at least the mean cube of the half-length divided by
its mean, hence at least $R^{-2}$ by Jensen. Minimize over such
functionals. This proves the first bound in \eqref{eq:threebounds}.
The next is the resistance triangle inequality for the Laplacian
$C'$. Indeed currents from one vertex to two others have nonnegative
mixed product in the inverse form by the maximum principle.

By polarization $81q^4D(d)$ is the Gram determinant of two of the
$b_i$ in the inverse form. Use these two vectors as the first
coordinate directions, completing them to a basis of determinant
of magnitude one by the edges of any spanning tree extending this
pair. The quotient coordinates identify the three terminals and
use the remaining tree edges as a basis there. If $\tau_0$ is the
tree sum after this identification, the mean area of a planar
fiber in the chosen coordinates under uniform projection measure is
\[
                  M=4\tau'/\tau_0=4/(3u).
\]
Indeed the projection is the zonotope after identification and
the trees using two new edges have total weight $\tau_0/3$.
The Gram determinant above is $1/\det S$ for the Schur complement
$S$ of the other coordinates in the matrix of three times covariance
in this basis.

Apply a determinant-one map on the first two coordinates making
$S$ scalar and subtract the best linear prediction of those two
coordinates based on the rest, translating each planar fiber by minus the fitted
two-vector. Three times the resulting covariance in the plane is
$\sqrt{\det S}\,I_2$. On a planar set of area $A$ the integral of
squared distance to the origin is at least $A^2/(2\pi)$ by comparison
to the centered disk of the same area. Integrating over the quotient
and using Jensen gives $2\sqrt{\det S}\ge 3M/(2\pi)$. This proves
\eqref{eq:threebounds}.

In a cofactor of $C$ use the center coordinate vector and the
columns of $P$ as a triangular basis of determinant one. Dropping
the mixed block by the Schur complement inequality and using
\eqref{eq:threecov}, the determinant lemma and $\tau=3\tau'$ gives
\begin{equation}\label{eq:threeratio}
 \frac{\I(G)}{\I(G')}
 \le\frac{9-4q+2q^2U}{9}
 \left(1+q^2\sum_i W_i d_i+q^4\sum_{i<j}W_iW_jD(d)\right).
\end{equation}
All third-order minors of the Gram matrix vanish.

\subsection*{The scalar comparison}

Relabel so that $z_1\le z_2\le z_3$. We show that
\eqref{eq:threeratio} gives a strict gain for $0<q\le1$ if
\begin{equation}\label{eq:threeregion}
          z_1\ge13/54\qquad\text{or}\qquad
          z_1\ge2/9,\quad z_2=z_3 .
\end{equation}
We have $z_i\le1/2$ by the resistance triangle inequality.
Thus $.18\le U\le1/4$, since the maximum of $\sum z_i^2$ on
$2/9\le z_i\le1/2$, $\sum z_i=1$, is attained at a permutation
of $(2/9,5/18,1/2)$.

It suffices to check $q=1$ with $z,d$ fixed. Indeed we want
\[
 q\sum_i W_i d_i+q^3\sum_{i<j}W_iW_jD(d)
                 <\frac{4-2qU}{9-4q+2q^2U}.
\]
On the left each nonzero term has logarithmic derivative with
respect to $\log q$ at least $8/13$, since $W_i=2-q(1-2z_i)$
and $z_i\ge2/9$. On the right this derivative is at most
$(4-4U)/(5+2U)\le3.28/5.36<8/13$, by increasing $q$ to one
in its positive term.

Set $q=1$, $t=z_1$, $w=z_3-z_2$ and $r=1/3-t$. Then
\[
 z_{2,3}=(1-t\mp w)/2,\quad
 U=\tfrac34(2t-3t^2-w^2),\quad
 \sum_{i<j} W_iW_j=8+4U/3 .
\]
With $\beta=9.87/81>\pi^2/81$ put
\[
                 J(U)=(8+4U/3)\beta U^2+1-\frac9{5+2U}.
\]
This is increasing and convex on $[.18,1/4]$ by differentiation.
By \eqref{eq:threebounds} it suffices to prove
$\sum_i W_i d_i+J(U)<0$. On $[2/9,1/4]$ substitution at the two
endpoints and convexity give
\begin{equation}\label{eq:threeJ}
                     J(U)\le-.5728-1.08(1/4-U).
\end{equation}

Set $w_0=t^2/(1-t)$ and use the upper bounds
\[
 d_i\le a_i,\qquad
 a_1=t^2,\quad a_2=z_2^2,\quad a_3=\min(z_3^2,t^2+z_2^2).
\]
For $t\ge13/54$ we have
\begin{equation}\label{eq:threecap}
 \sum_i W_i d_i+J(U)\le
 \sum_i W_i a_i+J(U)-10\big(D(a)-\beta U^2\big)_+ .
\end{equation}
Indeed each partial derivative of $D$ on the box $[0,a]$ is at
most $(a_2+a_3)/2$. For $w\le w_0$ the latter is bounded by
$((1-t)^2+w_0^2)/4$, and for larger $w$ it only decreases. This
upper bound is at most $.146$ by convexity in $t$ and substitution
at $13/54,1/3$. Thus ten times the derivative is below
$1+2t\le W_i$. Integrate from $d$ to $a$ and apply
\eqref{eq:threebounds}.

For $w>w_0$ the right side of \eqref{eq:threecap} decreases.
Indeed $a_3=t^2+z_2^2$ and $D(a)=t^2 z_2^2$. The derivative of
the linear sum in $w$ is $t^2-(W_2+W_3)z_2$. The increase from
the final term is at most $10t^2z_2$ per unit $w$ since $U$
decreases. The combined derivative is negative by $z_2\ge t$
and $W_2+W_3=4-2t$. Hence we can take
$0\le w\le\min(w_0,1-3t)$, with $a_i=z_i^2$.

For $13/54\le t\le t_*=1-1/\sqrt2$ we have $U\ge2/9$ and
\begin{equation}\label{eq:threegap}
                       D(a)-\beta U^2>.00050 .
\end{equation}
For $U$ use $w=w_0$ and concavity of
$2t-3t^2-t^4/(1-t)^2$ to check the endpoints. For the difference
use $D(a)=(1-2t)(t^2-w^2)/4$. Its difference with $\beta U^2$
is decreasing in $w^2$ since $-(1-2t)/4+(3/2)\beta U<0$.
At $w=w_0$,
\[
 D(a)=\left(\frac{t(1-2t)}{2(1-t)}\right)^2>.00675,\qquad
 \frac{\beta U^2}{D(a)}
       =\frac{9.87}{36}\left(\frac1{1-t}+1-2t\right)^2<.925 .
\]
The first function is increasing and the second decreasing on the
interval. This gives \eqref{eq:threegap}. For $t\ge t_*$ we also
have $U\ge2/9$ by $w\le1-3t$.

Expansion and \eqref{eq:threeJ} give
\begin{equation}\label{eq:threeestimate}
 \sum_i W_i z_i^2+J(U)
  \le 5/9-.5728+2.07r^2-1.5r^3+(.69+1.5r)w^2 .
\end{equation}
For $13/54\le t\le t_*$ the right side is below $.0045$.
Replace the last term by $.83w_0^2$ and check endpoints by
convexity of the resulting function of $t$. For $t\ge t_*$
it is negative already, since $r<.041$ and $w<.122$.
Thus \eqref{eq:threecap} and \eqref{eq:threegap} suffice.

Finally, if $2/9\le t\le13/54$ and $w=0$, use \eqref{eq:threecap}
with nine instead of ten, since $(a_2+a_3)/2\le(7/18)^2$.
Now $U\ge2/9$ and
\[
 D(a)=t^2(1-2t)/4>.0068,\qquad
 \frac{\beta U^2}{D(a)}
      =\frac{9.87}{36}\frac{(2-3t)^2}{1-2t}<.88
\]
by evaluating both at the left endpoint, as the first is increasing
and the ratio decreasing. The right side of \eqref{eq:threeestimate}
is below $.0064$ at $r\le1/9$ and $w=0$.
The saving $9(.0068)(.12)$ suffices.

\begin{proof}[Proof of Theorem~\ref{thm:threestar}]
By compactness the bound in \eqref{eq:threeratio} is uniformly
below one for $2/3\le q\le1$, \eqref{eq:threebounds},
\eqref{eq:threeregion}, $\sum_i z_i=1$ and sorted $z_i\le1/2$.
Suppose the $h_i$ themselves satisfy \eqref{eq:threeregion} in
place of the $z_i$. Then $q\ge2/3$, and for $q\le1$ the $z_i$
satisfy \eqref{eq:threeregion} as written. A uniform strict
bound persists for $q\le1+\epsilon$ for sufficiently small
absolute $\epsilon>0$, since otherwise a subsequential limit
at $q=1$ would contradict the preceding estimate.

In a triangle-free cubic graph any two neighbors $j,k$ of $o$ are
nonadjacent. Test the resistance formula
$\max_y(2(y_j-y_k)-y^\top Ly)$ with $y_j=1/3,y_k=-1/3$
and zero elsewhere to get $R_L(j,k)\ge2/3$. If their neighborhoods
differ choose an exclusive neighbor of each. Give them the
additional values $1/12,-1/12$, respectively. This increases
the test value by at least $4/36-8/144=1/18$, giving $h_i\ge13/54$.
If the neighborhoods agree, interchanging $j,k$ is an automorphism
fixing the third terminal, so the other two $h$ values agree.
Apply this argument to the pair with smallest $h_i$.

Finally $\sum_o q_o=n-2$ by \eqref{eq:threestarprob} and the
tree degree sum. Hence at least $\epsilon n/(1+\epsilon)$
vertices have $q_o\le1+\epsilon$. Greedy selection keeps at least
one fourth in an independent set. Eliminate any such set in any
order. Each later center retains its three unit edges and its
original $h_i$ by Schur complementation, even when some terminals
are shared. Thus the bound iterates.
\end{proof}

\section{Collapsing a triangle}\label{sec:collapse}

The covariance identity \eqref{eq:threecov} also gives a useful
reduction in the reverse direction, from a triangle to a star.
Here each corner of the triangle has one outgoing edge. These
three edges can have different weights, which will allow us to
apply the reduction to adjacent triangles.

\begin{theorem}\label{thm:collapse}
Let three vertices of a connected weighted graph $G$ span a
triangle of unit edges, each vertex having precisely one further
edge of weight $0<w_i\le1$ to a vertex $v_i$ outside the triangle.
The vertices $v_i$ may coincide. Delete the three triangle vertices
and their incident edges. Replace them by one vertex $o$ with three
edges to the same $v_i$ of respective weights $3w_i/(3+w_i)$.
For the resulting graph $G_0$,
\[
                     \I(G)\le \tfrac{25}{27}\,\I(G_0).
\]
Equality holds exactly when all three outgoing edges are bridges.
\end{theorem}

The rest of the graph can have arbitrary positive weights.
By rescaling, for a triangle with three edges of common weight $b$
and outgoing edges of weights $w_i\le b$, the same bound holds
with new weights $3bw_i/(3b+w_i)$.

\subsection*{An exact quadratic form}

Write
\[
 a_i=\frac{w_i}{3+w_i},\qquad
 \delta_i=\Pr(ov_i\text{ omitted in a weighted tree of }G_0),\qquad
 \alpha_i=a_i\delta_i,\qquad S=\sum_i\alpha_i .
\]
Here $ov_i$ means the particular edge of weight $3a_i$. We have
\begin{equation}\label{eq:collapsebounds}
 0<a_i\le1/4,\qquad 0\le\delta_i\le\frac1{1+2a_i},\qquad
             \alpha_i\le1/6,\qquad S\le1/2 .
\end{equation}
Indeed $1-\delta_i\ge a_i/\sum_j a_j$ by testing resistance on
potentials supported at $o$. Use $\sum_{j\ne i}a_j\le1/2$.

Make $Y$ from $G_0$ by splitting each of the three edges into
edges of weights $3,w_i$ in this order starting at $o$. Write
$p_i$ for the intermediate vertices. Eliminating $o$ electrically
from $Y$ gives $G$ with triangle vertices $p_i$. Thus
\[
              9\tau(G)=\tau(Y)=\prod_i(3+w_i)\,\tau(G_0),
\]
where the second equality uses elimination at the three $p_i$.

Ground a vertex outside the triangle. Let $y$ be a potential
on $G_0$ and set
\[
  y_{p_i}=y_o+x_i,\qquad \sum_i x_i=0,\qquad u_i=y_o-y_{v_i}.
\]
Let $C,C_0$ denote the grounded matrices of three times covariance
for $G,G_0$. In these coordinates the quadratic form of $C$ is
\begin{equation}\label{eq:collapseform}
       y^\top C_0 y+\sum_i
        \left[c_i(u_i+x_i)^2-g_i u_i^2+l_i x_i^2\right]
\end{equation}
where
\[
 c_i=w_i^2(1+2\delta_i-2\alpha_i),\quad
 g_i=9a_i^2(1+2\delta_i),\quad l_i=5-3S+24\alpha_i .
\]

To see this, in $Y$ the omission probabilities for the two halves
of edge $i$ are $\alpha_i,\delta_i-\alpha_i$. Indeed a tree using
both corresponds to an included edge of $G_0$ with weight factor
$3+w_i$, and if the edge is omitted the two pendant extensions
have weights $w_i,3$, respectively. The theta contribution in
\eqref{eq:theta} is unchanged, since the same expansion applies to
every connected spanning subgraph with two extra edges and preserves
the theta endpoints in either direction. Thus the form for $Y$ is
\eqref{eq:collapseform} with $9(1+2\alpha_i)$ in place of $l_i$.

The star at $o$ in $Y$ has weights three. By \eqref{eq:threecov},
scaling the identity by nine, we must subtract
$\sum_i W_i(x_j-x_k)^2$ from the form for $Y$ to get that for
$G$, taking the other two indices $j,k$ in each term. Indeed
$y_o$ is the average of the $y_{p_i}$. In \eqref{eq:threestarprob},
$q=2-S$ and $h_i=(1+2q)/3-(1-\alpha_i)$, so
$W_i=4/3-S/3+2\alpha_i$. Since $\sum x_i=0$, the subtraction is
\[
     \sum_i\Big(2\sum_j W_j-3W_i\Big)x_i^2
                     =\sum_i (4+3S-6\alpha_i)x_i^2 .
\]
This proves \eqref{eq:collapseform}.

\subsection*{A determinant of order three}

For a triple $b$ put $D_b=\operatorname{diag}(b_i)$ and
$e_2(b)=\sum_{i<j}b_i b_j$. Use $x=Xz$ with the columns of $X$
equal to $(1,0,-1)^\top,(0,1,-1)^\top$. Thus
$\det(X^\top D_b X)=e_2(b)$. Write $u=By$ and put
\[
 R=B C_0^{-1}B^\top,\qquad
 K=D_c-D_g-D_c X(X^\top D_{c+l} X)^{-1}X^\top D_c .
\]
The change from $(y_o,z_1,z_2)$ to the three potentials $y_{p_i}$
has determinant of magnitude three. The Schur complement of the
$z$ block in \eqref{eq:collapseform} is $C_0+B^\top K B$.
Using the tree ratio, \eqref{eq:normalization} and the determinant
lemma gives
\begin{equation}\label{eq:collapseratio}
 \frac{\I(G)}{\I(G_0)}
        =\frac{\prod_i (1-a_i)^2}{81}\, e_2(c+l)\det(I+RK).
\end{equation}

Let $s_i=1-g_i/c_i-g_i/l_i$. These numbers lie in $[0,1]$ by
the scalar calculation below. Dropping $\sum x_i=0$ in minimizing
\eqref{eq:collapseform} over $x$ for fixed $u$ gives
\[
 K+D_g\succeq D_{cl/(c+l)}\succeq D_g,\qquad
 Z_*=I-D_g^{1/2}(K+D_g)^{-1}D_g^{1/2}\succeq D_s ,
\]
with arithmetic on triples componentwise. The first comparison
holds for every $u\in\R^3$ by minimizing just the sum in
\eqref{eq:collapseform}. Also $Z_*\prec I$ and
\[
        T=I-D_g^{1/2}R D_g^{1/2}\succeq0,\qquad
        T_{ii}\ge \delta_i^2(3-2\delta_i).
\]
Indeed $C_0\succeq B^\top D_g B$ by \eqref{eq:theta}. For the
diagonal use \eqref{eq:chordres} on the edge of weight $3a_i$,
giving $R_{ii}\le ((1-\delta_i)/(3a_i))^2$, and use
$1-(1+2\delta)(1-\delta)^2=\delta^2(3-2\delta)$.

Factor the determinant in \eqref{eq:collapseratio} using its value
at $R=D_g^{-1}$. Then
\begin{align*}
 \frac{\det(I+RK)}{\det(I+D_g^{-1}K)}
    &=\det(I-T^{1/2} Z_* T^{1/2})\\
    &\le\det(I-D_s^{1/2}T D_s^{1/2})
       \le\prod_i(1-s_i\delta_i^2(3-2\delta_i)).
\end{align*}
Here we used determinant monotonicity on positive definite matrices,
interchanged factors under the determinant and applied Hadamard.
The comparison determinant satisfies
\[
             e_2(c+l)\det(I+D_g^{-1}K)=e_2(l)\prod_i c_i/g_i .
\]
This follows by evaluating the determinant of
$\sum_i[c_i(u_i+x_i)^2+l_i x_i^2]$ in variables $(u,z)$ divided
by $\det D_g$, eliminating $z$ first on the left and $u$ first
on the right. Since $(1-a_i)^2c_i/g_i=1-2\alpha_i/(1+2\delta_i)$,
we conclude
\begin{equation}\label{eq:collapsescalar}
 \frac{\I(G)}{\I(G_0)}
 \le\frac{e_2(l)}{81}
      \prod_i\left(1-\frac{2\alpha_i}{1+2\delta_i}\right)
                    (1-s_i\delta_i^2(3-2\delta_i)).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:collapse}]
Fix $i$ and write $a=a_i,d=\delta_i,\alpha=ad,s=s_i$.
By \eqref{eq:collapsebounds} we have $l_i\ge4+21ad$, using
$\sum_{j\ne i}\alpha_j\le1/3$. We claim
\begin{equation}\label{eq:collapsegain}
 \left(1-\frac{2ad}{1+2d}\right)s(3-2d)
          \ge \frac{4a}{1+2d}-4a^2+4a^3 .
\end{equation}
Indeed
\[
 s\ge1-\frac{(1-a)^2(1+2d)}{1+2d-2ad}
          -\frac{9a^2(1+2d)}{4+21ad}.
\]
Substitute this bound in the left side of \eqref{eq:collapsegain},
subtract $4a/(1+2d)-4a^2$, and multiply by $(4+21ad)/a$.
The result is
\[
      8(1-d)+a(-23+14d-6d^2)+a^2(75d+6d^2).
\]
This is concave in $d$ and at least $30a^2$ at both endpoints.
Indeed at zero it is $8-23a\ge30a^2$, and at $1/(1+2a)$ its
excess over $30a^2$ is
$a(1-4a)(1+23a+30a^2)/(1+2a)^2$. Since $4+21ad\le15/2$,
this proves \eqref{eq:collapsegain}, also verifying $0<s<1$.

It follows that each pair of factors indexed by $i$ in
\eqref{eq:collapsescalar} has product at most
$1-2\alpha+4\alpha^2-4\alpha^3$. Indeed multiply
\eqref{eq:collapsegain} by $d^2$, add $2ad/(1+2d)$ and use
$d\le1$. Write $k(x)=1-2x+4x^2-4x^3$. We claim
\[
          k(x)\le(1+3x)^{-2/3}\qquad(0\le x\le1/6),
\]
strictly for $x>0$. Indeed $k(x)>0$ there and the derivative of
$\log k(x)+(2/3)\log(1+3x)$ is
\[
          \frac{-2x(1-10x+22x^2)}{k(x)(1+3x)} .
\]
The quadratic decreases from positive to negative, so the maximum
is at an endpoint. At zero there is equality and at $1/6$ use
$(41/54)^3(3/2)^2<1$.

Put $b_i=1+3\alpha_i$ and let $B=1+S$ be their mean.
As $l_i=5B+8(b_i-B)$, we have
\[
     e_2(l)/75=B^2-\frac{32}{75}\sum_i(b_i-B)^2
                          \le\Big(\prod_i b_i\Big)^{2/3}.
\]
For the inequality set $y_i=b_i/B$. Each $y_i\ge3/4$ since
there are three $b_i$ in $[1,3/2]$. On $[3/4,\infty)$,
$\log y\ge y-1-5(y-1)^2/8$. The derivative of the difference
is $(y-1)(5/4-1/y)$, so check $1$ and $3/4$ using
$\log(4/3)<37/128$ from the series for $2\operatorname{arctanh}(1/7)$
with all denominators after the first bounded below by three.
Summing and exponentiating gives
$(\prod_i y_i)^{2/3}\ge1-(5/12)\sum_i(y_i-1)^2$.
Use $5/12<32/75$ and multiply by $B^2$.
Substitution in \eqref{eq:collapsescalar} gives the factor $75/81$.

Equality requires all $\alpha_i=0$. This means each new edge
is in every spanning tree of $G_0$, equivalently the three
exterior endpoints lie in distinct components of the exterior
graph. This is precisely the condition that the three outgoing
edges of $G$ are bridges. In that case the exterior components
and the three intervals of the bridges contribute common direct
factors up to linear equivalence. Indeed their zero-sum spaces,
the bridge directions and the triangle space form a direct sum,
as seen by summing coordinates over each exterior component.
Each bridge interval contributes one to $\I$, regardless of its
length. The remaining unit triangle has tree sum three and three
covariance conductances $5/3$ by \eqref{eq:theta}, giving the
ratio $25/27$.
\end{proof}

For a connected loopless cubic multigraph $H$ with unit weights,
let $F(H)$ replace each vertex by a triangle, assigning the three
incident edges to its three different corners. All weights in
$F(H)$ are one. This gives a simple cubic graph even if $H$ has
parallel edges.

\begin{corollary}\label{cor:rounds}
For $H$ as above on $n$ vertices and every integer $k\ge1$,
\[
            \log\I(F^k(H))\le\log\I(H)-\frac{13}{400}(3^k-1)n .
\]
In particular $\I(F^k(H))<1$ for $k\ge3$ if $H$ is simple and
for $k\ge4$ in general.
\end{corollary}
\begin{proof}
Collapse the $n$ triangles of $F(H)$ successively. Each original
edge changes weight from one to $3/4$ and then $3/5$ as its two
ends are processed. The weights on the final graph are equal,
so the common scale has no effect on $\I$. This proves the estimate
for $k=1$ since $\log(27/25)\ge 1/13>13/200$ by
$\log x\ge2(x-1)/(x+1)$ for $x\ge1$. Iteration gives the stated sum.

For simple $H$ start with a spanning tree and add the $n/2+1$
remaining edges in any order. At each step the endpoints are
nonadjacent and both have current degree at most two. Their
resistance is at least one by testing potentials $1/2,-1/2$
at the two endpoints and zero elsewhere. The determinant lemma
thus gives $\tau(H)\ge2^{n/2+1}$. By Theorem~\ref{thm:cubiccount},
$\log\I(H)<n\log(A_*/2)<.84n$, since $A_*<4.6$ and
$e^{.84}>2.3$ by the first five terms of its series.
Three rounds save $169n/200$. For a multigraph apply the simple
case after the first round.
\end{proof}

\subsection*{One expansion and partial expansions}

The preceding argument uses only estimates on graphs. The
dimension-dependent loss in the general bound of
Theorem~\ref{thm:entropy} in the appendix is small enough to give more.

\begin{corollary}\label{cor:many}
Let a connected, loopless weighted graph $G$ on $n$ vertices
contain $t$ vertex-disjoint triangles. In each of them the three
edges must have the same weight, and each corner must have
precisely one further edge, leading outside that triangle and of
weight no larger than the common weight. Then
\[
            \log\I(G)< .057(n-1)-\big(.114+\log(27/25)\big)t.
\]
In particular $\I(G)<1$ if $10t\ge3(n-1)$. This applies to
every connected simple unweighted cubic graph with that many
vertex-disjoint triangles.
\end{corollary}

\begin{proof}
Contract the triangles successively by Theorem~\ref{thm:collapse}
and its scaled version. Each outgoing edge of weight $w$ changes
to $3bw/(3b+w)<w$ at a triangle of edge weight $b$. The hypotheses
therefore persist at all unprocessed triangles, even when several
edges join two of the triangles. Every contraction preserves
connectivity and leaves a loopless graph, allowing parallel edges.
The resulting graph has $n-2t$ vertices and at least two, since
a lone triangle needs an outside neighbor, and two or more
triangles give at least two remaining vertices. If $t=0$ we use
our standing assumption $n\ge2$. Apply Theorem~\ref{thm:entropy}
to its zonotope of dimension $n-2t-1$. Adding the logarithmic
gains gives the strict upper bound
$.057(n-2t-1)-t\log(27/25)$ as claimed. Use
$\log(27/25)\ge1/13>.076$ for the sufficient condition.
\end{proof}

In particular, for every connected loopless cubic multigraph $H$
on $N$ vertices with unit weights we have
\[
                        \log\I(F(H))<-(19N+57)/1000 .
\]
Indeed $n=3N$ and $t=N$. This requires no lower bound on the
number of spanning trees of $H$.

\section{A determinant estimate without a spectral gap}\label{sec:anchormixed}

The graphs in this section are simple and unweighted. Recall
$r_i=(Q^2)_{ii}$, $R_a=\tr Q^a$ and $b_i$ from \eqref{eq:vertex}.
Write $B=\sum_i b_i$ and $Y=B+R_2$. We need an estimate that
allows some of the $r_i$ to stay large. We adapt the cut argument
of the companion paper, keeping the quadratic correction in
the determinant and controlling the perturbation by $Y$.

\begin{lemma}\label{lem:anchormixed}
Suppose along a sequence of graphs there are even integers $m\to\infty$
such that
\[
 U=\sum_{a=2}^m R_a=O(Y),\qquad
 \sum_{a=2}^m\sum_{i\in S}(Q^a)_{ii}=o(Y)
                  \quad\text{whenever }|S|=O(Y/m).
\]
Put $T=\sum_{a=2}^m R_a/a$. There is a vertex set $R$ omitting
a set $S$ of $O(Y/m)$ vertices (called anchors) such that
\begin{align}
 \log\I(Z)&\le -B+2T+o(Y), \label{eq:anchorrough}\\
 \log\I(Z)&\le \sum_{i\in R}\log(C_{ii}/d_i^2)
      -\sum_{\substack{ij\in E(G)\\i,j\in R}}\frac{c_{ij}^2}{C_{ii}C_{jj}}
      +2T+o(Y). \label{eq:anchorfine}
\end{align}
\end{lemma}

\subsection*{A bound for walks confined to a vertex set}

Let $W$ be any set with $r_i\le u$ on $W$. A rooted walk of length
$a\ge2$ in $W$ returning to its start $i$ with its first $a$ vertices
distinct has weight equal to the product of the transition probabilities.
Let $S$ be its vertex set, $j$ the last vertex before returning and
$\mathcal P$ the path before the closing edge. The event in
\eqref{eq:vertex} with first sample $j$ and $\mathcal P\subseteq
\mathcal T$ contributes at least the walk weight times
\begin{equation}\label{eq:onepath}
             \exp(-\sqrt{au})\big(1-P_i(S)\big)^2,\qquad
                  P_i(S)=\sum_{v\in S}P_{iv}.
\end{equation}
For each $i$ these events can be summed over the walks since
$j$ and the unique tree path to it specify the walk.

Indeed put $s=\sum_{v\in S}d_v$. Let $N$ be the matrix of incidence
columns along the path multiplied on the left by $D^{-1/2}$.
Its range consists of the vectors on $S$ orthogonal to the unit
vector $v$ with entries $\sqrt{d_k/s}$ there. For an orthonormal
basis matrix $V$ of this range,
\[
 \Pr(\mathcal P\subseteq\mathcal T)=\det(N^\top H^+N)
 \ \ge\ \frac{s}{\prod_{k\in S} d_k}\exp(-\sqrt{au}).
\]
In fact $\det(N^\top N)=s/\prod_{k\in S}d_k$ by the path minors.
Schur complementation on the complement of the kernel gives
$V^\top H^+V\succeq(V^\top HV)^{-1}$. Thus
$\log\det(V^\top H^+V)\ge\tr(V^\top QV)=-v^\top Q_{SS}v
\ge-\sqrt{au}$ by the Frobenius norm.

Condition on the path. The second sample in \eqref{eq:vertex} must
belong to the component rooted at $i$ after the path edges are
deleted. With $O=S^c$ and $g$ the vector on $O$ indicating neighbors
of $i$, Lemma~\ref{lem:root} gives conditional probability
\[
        g^\top L_{OO}^{-1} g/d_i
                 \ge d_i(1-P_i(S))^2/s .
\]
Test the quadratic variational formula on the constant vector with
value $(\sum g_k)/s$, using the cut capacity at most $s$. If $O$
is empty both sides are zero. Multiplying by the path probability
and $1/d_i$ proves \eqref{eq:onepath}.

For $u$ small let $\ell$ be the largest even integer at most $u^{-1/8}$
and set $M=Q_{WW}$, restricting before taking powers. We claim
\begin{equation}\label{eq:localmixed}
                      \ell\,\tr M^\ell=O(Y)
\end{equation}
uniformly in $W$. Use the traces of powers from 2 through $\ell$,
which count walks with their weights since the degree factors
telescope. We discard two types of walks.
\begin{enumerate}
\item For a repeated vertex at a specified pair of positions
with cyclic separation $j$ in a walk of length $a$, the total
weight is $\sum_{i\in W}(M^j)_{ii}(M^{a-j})_{ii}\le uR_2$.
Indeed both lengths must be at least two and
$|(M^j)_{ii}|\le r_i$ for $j\ge2$ by $\|M\|\le1$.
Thus the sum lost over all lengths is $O(u\ell^3 R_2)$.
\item At length $a\ge3$ discard walks visiting a vertex of
degree less than $u^{-1/4}$. Let $F$ keep just the entries of $M$
in those rows. Then $\|F\|\le u^{3/8}$. In the bilinear form for
$F_{ij}=\sqrt{P_{ij}P_{ji}}$ on the retained entries, Cauchy uses
row sums at most one of the first factor squared and column sums
at most $u^{-1/4}r_j$ of the second. A specified visit costs
$\tr(FM^{a-1})\le u^{3/8}R_2$ by diagonalizing $M$.
Summing costs $O(u^{3/8}\ell^2 R_2)$. At length two we may drop
the entire trace at cost at most $R_2$.
\end{enumerate}
For each remaining walk $P_i(S)\le\ell u^{1/4}$, so the factor
in \eqref{eq:onepath} is at least $1/2$ for small $u$.
Thus the trace sum is at most $2B+O(R_2)$. Each even trace is
at least $\tr M^\ell$, proving \eqref{eq:localmixed}.

\subsection*{A principal minor}

Write $\sigma_1=0<\sigma_2\le\cdots\le\sigma_n$ for the eigenvalues
of $H=I-Q$. Let $p$ count those below $1/m$ and let $V$ have the
corresponding orthonormal eigenvectors as columns. Since $m$ is
even, $p\le4R_m\le 8U/m=O(Y/m)$ and $p<n$ by $\tr H=n$.
Set
\[
 K=V^\top(H+\operatorname{diag}(r_i^2/m))V .
\]
Then $-\log\det K=o(Y)$. To see this, let $N(t)$ count eigenvalues
of $K$ at most $t\le m^{-2}$. Each unit vector $x$ in the corresponding
subspace lifted by $V$ has $H$-energy at most $t$ and
$\sum_i r_i^2 x_i^2\le mt$. Outside $W=\{i:r_i\le(mt)^{1/4}\}$
its squared norm is at most $\sqrt{mt}$. Thus restriction to $W$
is injective, and the restricted vector extended by zero has energy
at most $2t+4\sqrt{mt}$ by $\|H\|\le2$. By min--max $Q_{WW}$ has
at least $N(t)$ eigenvalues at least $1-O(\sqrt{mt})$.
Use \eqref{eq:localmixed} with $\ell$ of order $(mt)^{-1/32}$.
Each such eigenvalue contributes at least $1/2$ for large $m$,
so $N(t)=O(Y(mt)^{1/32})$. Integration of $N(t)/t$ through
$m^{-2}$ costs $O(Ym^{-1/32})$ and above it to one at most
$2p\log m=o(Y)$. Since $0<K\preceq(2/m)I$, this proves the assertion.

For $|S|\le p$ put
\[
 A_S=\sum_{\substack{J\subseteq\{1,\ldots,p\}\\ |J|=|S|}}
       \det(V_{S,J})^2\prod_{j\le p,\,j\notin J}\sigma_j .
\]
By determinant expansion and Cauchy--Binet,
$\det K=\sum_S A_S \prod_{i\in S}(r_i^2/m)$.
The empty set contributes zero. The weights sum to at most
$\exp(R_2/m)$ since $r_i\le1$. Choose a nonempty $S$ maximizing
$A_S$, and write $s=|S|$, $R=S^c$. In the analogous eigenbasis
expansion of $\det H_{RR}$ keep the terms using all eigenvectors
beyond $p$. Complementary minors of the orthogonal eigenbasis have
equal absolute values, whence
\[
 \det H_{RR}\ge A_S\prod_{j>p}\sigma_j,\qquad
           -\log\det H_{RR}\le-\sum_{j>p}\log\sigma_j+o(Y).
\]

For $-1\le x<1$ let $E_m(x)=-\log(1-x)-\sum_{a=1}^m x^a/a$.
On the negative half it lies between $-|x|^m/m$ and zero by
alternation. For $x\ge0$ it lies between zero and
$x^m\log(1/(1-x))$. On $x=1-\sigma_j$ for $j>p$ the positive
remainders therefore sum to at most $R_m\log m=o(Y)$.
The omitted eigenvalues of $Q$ are positive and $\tr Q=0$, so
\begin{equation}\label{eq:dirichletmixed}
 -\log\det H_{RR}\le T+o(Y),\qquad
              \sum_{j=1}^s\log^+(1/\gamma_j)=o(Y),
\end{equation}
where $\log^+x=\max(0,\log x)$ and $\gamma_j$ are the increasing
eigenvalues of $H_{RR}$ extended by twos. Indeed, to see the
second assertion, marking one visit to $S$ and rotating the walk
gives
\[
 0\le\sum_{a=2}^m (R_a-\tr Q_{RR}^a)/a
     \le\sum_{a=2}^m\sum_{i\in S}(Q^a)_{ii}=o(Y).
\]
For $Q_{RR}$ the negative remainders cost at most $R_m/m$ in
absolute sum, so the first bound of \eqref{eq:dirichletmixed}
forces the sum of positive remainders to be $o(Y)$. The first
$s$ truncated sums cost at most $s(1+\log m)=o(Y)$ from above.

\subsection*{Recovering the remaining coordinates}

Use the Schur complement $L_*=L_{SS}-L_{SR}L_{RR}^{-1}L_{RS}$
with tree sum $\tau_*$. This is a connected weighted Laplacian.
Its off-diagonal entries are nonpositive by the maximum principle
for $L_{RR}^{-1}$. Its energy at specified values on $S$ is the
minimum over all extensions, by completing the square. Thus its
kernel consists of constants.

We recall the cut construction in the present notation. We seek
$s-1$ cuts with indicators on $S$ forming an integer basis modulo
constants and capacities $k_j$ (numbers of crossing edges) satisfying
\[
          \log\frac{\prod_j k_j}{\tau_*}
                 \le O\left(s+\sum_{j=1}^s\log^+(1/\gamma_j)\right).
\]
For $s=1$ there is nothing to do. Otherwise start with singleton
groups in $S$. With $q\ge2$ groups, contract each group in the
graph of $L_*$. Denote their degrees by $a_i$. Let $h_i$ be the
harmonic extension of each group indicator in the original graph.
These functions are nonnegative, sum to one and have energies
$a_i$. Put $\gamma=\gamma_{\lceil q/32\rceil}$,
\[
       g_i=\max(0,\min(h_i-1/8,7/8-h_i,1/8)),\qquad
                 t_i=\sum_{v\in R}d_v g_i(v)^2.
\]
Each $g_i$ vanishes on $S$ and has energy at most $a_i$.

Fewer than half the groups can have $t_i>64a_i/\gamma$.
Otherwise, for the $k\ge q/2$ such groups use $g_i/\sqrt{t_i}$.
Their Gram matrix in the degree inner product has trace $k$ and
norm at most eight, by Cauchy since at most eight functions are
nonzero at a vertex. Hence at least $k/16$ eigenvalues are at
least $1/2$. A linear combination with unit coefficient vector
in the corresponding subspace has squared degree norm at least
$1/2$ and energy at most $16\gamma/64$, by overlap at most
sixteen on edges. This contradicts min--max for the Dirichlet
matrix $H_{RR}$ or the dimension of the space if
$\lceil q/32\rceil>|R|$.

For each remaining group threshold $h_i$ uniformly in $[1/4,3/4]$.
Edges with an endpoint in this range number at most $64t_i$
since $g_i=1/8$ there. Their expected contribution is at most
$2\sqrt{64t_i a_i}$ by Cauchy, using crossing probability at most
twice the absolute difference. All other crossing edges have
difference at least $1/2$ so number at most $4a_i$. Some cut
extending the group indicator thus has capacity $O(a_i/\sqrt\gamma)$.

More than half the groups also have expected degree below four in
a weighted tree of the contracted graph, by the tree degree sum.
Choose a group $i$ satisfying both properties. Some neighbor $j$
has $a_i\tau_{\rm after}/\tau_{\rm before}<4$, where the tree
sums are after and before identifying $i,j$. Indeed the inclusion
probability of their edge is its weight times that ratio by
contraction. Sum over neighbors and use the expected degree bound.
Store the cut for $i$ and identify the groups. The tree ratios
telescope to $1/\tau_*$ and each index $\lceil q/32\rceil$ occurs
at most 32 times, proving the claimed capacity estimate. The stored
indicators form the required basis. An integer function constant
on the current groups becomes constant on the merged groups after
subtracting the unique multiple of the indicator of $i$ given by
the difference of the values on $i,j$.

\begin{proof}[Proof of Lemma~\ref{lem:anchormixed}]
Let $X'$ consist of $X_i/d_i$ for $i\in R$ and the $s-1$ sums of
coordinates of $X$ on the stored cuts. Deleting a coordinate in $S$
and using the integer basis property gives
\[
 \det(3\Cov X')=\I(Z)\tau^2/\prod_{i\in R}d_i^2
                     =\I(Z)\tau_*^2\det(H_{RR})^2
\]
by \eqref{eq:normalization} and Schur complementation. In fact
subtracting the indicator value at the deleted coordinate makes
the cut rows zero there without changing the sums. Each cut sum
has absolute value at most $k_j$ by the segment representation.
Bounding its factor by $3k_j^2$, the determinant inequality for
principal blocks and \eqref{eq:dirichletmixed} give
\[
 \log\I(Z)\le\log\det(D_R^{-1} C_{RR}D_R^{-1})+2T+o(Y),
 \qquad D_R=\operatorname{diag}(d_i:i\in R).
\]
The diagonal bound and $\log(1-b_i)\le-b_i$ give
\eqref{eq:anchorrough}, since at most $s=o(Y)$ is lost on $S$.
For \eqref{eq:anchorfine} normalize the block to diagonal one,
obtaining $I-F$ with $F$ symmetric nonnegative by \eqref{eq:theta}.
Positive definiteness gives $\|F\|<1$ by testing on absolute
values. All power traces of $F$ are nonnegative. Thus
$\log\det(I-F)\le-\tr F^2/2$. Keeping the terms of the latter
sum on original edges proves the assertion.
\end{proof}

\section{A criterion using short closed walks}\label{sec:mixed}

In this section $G$ is connected, simple and unweighted, with minimum
degree at least three. Recall $r_i=(P^2)_{ii}$, $R_a=\tr P^a$ and
$B=\sum_i b_i$ from \eqref{eq:vertex}. Call a closed walk nontrivial
if deleting successive pairs of mutually reversed steps does not
reduce it to the empty walk. Write $e_a(i)$ for the probability
of such a return at time $a$ starting from $i$.

\begin{theorem}\label{thm:mixed}
There are absolute constants $c,\delta>0$ and an integer $k\ge3$
such that
\begin{equation}\label{eq:mixed}
       \sum_{a=3}^k\sum_i r_i e_a(i)\le\delta R_2
         \quad\Longrightarrow\quad \log\I(Z)\le-c(B+R_2).
\end{equation}
\end{theorem}

In particular, at girth greater than $k$ the left side of the
hypothesis is zero. Since $B\ge0$ by \eqref{eq:vertex} and
$R_2=2\sum_{ij\in E(G)}1/(d_i d_j)$, this proves the large-girth
bound in the introduction with no upper degree assumption. The criterion also applies if the
maximum two-step return probability is sufficiently small, since
$\sum_i r_i e_a(i)\le(\max_i r_i)R_2$ for $a\ge2$ by the
contraction property of $Q$.

For an example mixing the two regimes, take a cubic graph on $N$
vertices of increasing girth and a chain of $N$ cliques of order
$N$. Join successive cliques by three edges with distinct endpoints,
and the first clique to the cubic graph by three such edges.
For fixed $a$ the vertices in the cubic region far from the three
attachments have $e_a(i)=0$. Those within distance $a$ of the
attachments in that region number $O_a(1)$. Throughout the clique
region $e_a(i)\le r_i=O(1/N)$ for $a\ge2$. Thus the left side of
\eqref{eq:mixed} is bounded for each fixed $k$, while $R_2$ has
order $N$. The maximum two-step return stays bounded below and
$\sum_i e_3(i)$ has order $N$ from the triangles within the cliques.

It suffices to obtain the conclusion with an absolute $c$ eventually
along every sequence with $\sum_i r_i e_a(i)=o(R_2)$ for each fixed
$a\ge3$. Otherwise take violations for that $c$ with $k\to\infty$
and $\delta=1/k$. Along such a sequence choose even $m\to\infty$
so slowly that
\begin{equation}\label{eq:mixslow}
          \sum_{a=3}^m\sum_i r_i e_a(i)\le m^{-25}R_2 .
\end{equation}
Put
\[
 E_a=\sum_i e_a(i),\quad E_*=\sum_{a=3}^m E_a,\quad
 U=\sum_{a=2}^m R_a,\quad T=\sum_{a=2}^m R_a/a,\quad Y=B+R_2 .
\]
All constants below are absolute. We will compare $2T$ with the
diagonal and off-diagonal costs in the determinant. The part from
walks reducing to the empty walk can be computed on a tree.

\subsection*{Returns on the covering tree}

The covering tree rooted above $i$ consists of walks starting
at $i$ without immediate reversals, joined to their one-step
extensions and labeled by their endpoints. It is locally bijective
over the graph. Lifting a walk starting at $i$ records its reduced
walk, so the return probability at the root is
$p_i(a)=(P^a)_{ii}-e_a(i)$. Whether a closed walk reduces to the
empty walk is invariant under cyclic shift, since the transport
between fibers of the cover along a path is inverted by transport
along the reversed path. Rooted closed walks also retain their
probability under cyclic shift.

Let $\widetilde Q$ denote the symmetric normalized adjacency of
this tree. It has norm at most $\rho=2\sqrt2/3$. Indeed, on each
edge directed from parent $v$ to child $w$, use
$2|h_v h_w|\le h_v^2/\sqrt2+\sqrt2 h_w^2$ for a finitely supported
function $h$. The sum of coefficients at a nonroot is
$(d_v+1)/\sqrt2\le\rho d_v$, and the same bound holds at the root.
Apply $\widetilde Q$ once on each side of the root matrix element
to get
\[
           p_i(a)\le r_i\rho^{a-2}\quad(a\ge2),\qquad
                 U\le E_*+O(R_2),\qquad U\le m R_2 .
\]

For $0\le z\le1$, let $f_{i\to j}(z)$ be the generating function for
the time to first reach the parent labeled $j$ from a child labeled
$i$ on the covering tree, counting only finite times. Put
\[
 f_{i\to j}(z)=
     \frac{z}{d_i-z\sum_{k\sim i,\,k\ne j}f_{k\to i}(z)},\qquad
 A_i(z)=d_i-z\sum_{j\sim i} f_{j\to i}(z).
\]
The recursion follows by the first step and return from a child.
Truncating descendant depth with killing at the boundary amounts
to iterating the recursion from zero. The map preserves $[0,1/2]$
in every coordinate and contracts in the supremum norm because
the derivative row sum is at most
$4(d_i-1)/(d_i+1)^2\le1/2$. Thus its limit is the unique fixed
point in this box and is smooth by the implicit function theorem.
We suppress the argument at one. Write
\[
 S_i=\sum_{j\sim i}f_{j\to i},\qquad s_i=S_i/d_i,\qquad
 D_i^*=A_i^2\prod_{j\sim i}(1+f_{j\to i}/A_i).
\]
We have $1/d_i\le f_{i\to j}\le2/(d_i+1)$, $r_i\le s_i\le2r_i$,
$s_i\le1/2$, and
\begin{equation}\label{eq:mixD}
            d_i^2/2\le d_i A_i\le D_i^*\le d_i^2.
\end{equation}
For the last two inequalities retain the constant and linear terms,
then bound the product by $\exp(S_i/A_i)\le(1+S_i/A_i)^2$.

Summing excursions from the root gives $\sum_{a\ge0}p_i(a)z^a
=d_i/A_i(z)$. Consider
\[
 \Phi(z)=\sum_i\log A_i(z)-
          \sum_{ij\in E(G)}\log(1-f_{i\to j}(z)f_{j\to i}(z)).
\]
All partial derivatives in the individual $f$ variables vanish
along the solution, since
$f_{i\to j}(z)/(1-f_{i\to j}(z)f_{j\to i}(z))=z/A_i(z)$.
Thus $-z\Phi'(z)=\sum_i(d_i/A_i(z)-1)$.
Integrate to one, using
$1+f_{j\to i}/A_i=(1-f_{i\to j}f_{j\to i})^{-1}$. This gives
\[
 \Phi(1)=\tfrac12\sum_i\log D_i^*
       =\sum_i\log d_i-\sum_{a\ge1}\sum_i p_i(a)/a .
\]
Consequently
\begin{equation}\label{eq:mixT}
          2T\le \sum_i\log(d_i^2/D_i^*)+\tfrac23 E_*
                     \le O(R_2)+\tfrac23 E_* ,
\end{equation}
since $E_1=E_2=0$ and the tree returns decay geometrically.

\subsection*{Where nontrivial returns occur}

Put
\[
           W=\{i:r_i\le m^{-16},\ d_i\ge m^3\}.
\]
The total mass of nontrivial closed walks of lengths up to $m$
visiting a vertex outside $W$ is $o(R_2)$. Indeed a visit to
$r_i>m^{-16}$ costs at most $m^{17}m^{-25}R_2$ by cyclic rotation,
a union bound and \eqref{eq:mixslow}. Now restrict $Q$ to
$W'=\{i:r_i\le m^{-16}\}$, writing $M=Q_{W'W'}$. An edge from
a vertex of degree less than $m^3$ has transition above $m^{-3}$.
Let $F$ keep just the entries of $M$ with $P_{ij}>m^{-3}$. Its
operator norm is at most $m^{-13/2}$. Indeed
$F_{ij}=\sqrt{P_{ij}P_{ji}}$ on these steps. Apply Cauchy--Schwarz
in the bilinear form using selected row sums of $P_{ij}$ at most
one and selected column sums of $P_{ji}$ at most $m^3 r_j$.
Thus for $a\ge3$ marking one such step in a given position costs
\[
       |\tr(FM^{a-1})|\le \|F\|_{\rm op}\tr M^2
                                    \le m^{-13/2} R_2
\]
by diagonalizing the symmetric contraction $M$. Summing over
positions and lengths proves the assertion.

Within $W$ the total mass of walks with repeated vertices before
the closing step is at most $m^{-16}m^2U=o(R_2)$. Indeed, cyclically
shift a pair of visits at distance $b$ to begin at the first
visit. With $N=Q_{WW}$ this pair costs
$\sum_i(N^b)_{ii}(N^{a-b})_{ii}\le m^{-16}R_{a-b}$ for
$2\le b\le a-2$, since $(N^b)_{ii}\le r_i$, and adjacent
coincidences have mass zero. Sum over the at most $a$ positions
at each distance and then over lengths. Thus rooted simple cycles
of lengths three through $m$ within $W$ have mass $E_*-o(R_2)$.

\subsection*{Comparison of inclusion probabilities}

For $ij\in E(G)$ put $t_{ij}=\Pr(ij\in\mathcal T)$ and, with
$x=f_{j\to i}$ and $z=f_{i\to j}$,
\[
 t^*_{ij}=\frac{x+z-2xz}{1-xz}
          =x+\frac{(1-x)^2}{A_i},\quad
 h_{ij}=(t^*_{ij}-t_{ij})_+,\quad
 g_{ij}=(t_{ij}-t^*_{ij})_+.
\]
We will use the one-sided estimate
\begin{equation}\label{eq:mixerrors}
                 \sum_{ij\in E(G)}(1/d_i+1/d_j) h_{ij}=o(R_2).
\end{equation}
For $b=D^{-1/2}(e_i-e_j)$, Lemma~\ref{lem:tree} and even $m$ give
\[
         t_{ij}=b^\top H^+ b
            \ge b^\top\left(\sum_{a=0}^{m-1}Q^a\right)b .
\]
Here $H=I-Q$, $b$ is orthogonal to its kernel, and the difference
of the two matrix functions at $\lambda<1$ is
$\lambda^m/(1-\lambda)\ge0$.

On adjacent lifts of $i,j$ use the corresponding vector
$\widetilde b$. The full series gives
\[
  \widetilde b^\top(I-\widetilde Q)^{-1}\widetilde b
       =1/A_i+1/A_j-2x/A_i=t^*_{ij}.
\]
The diagonal terms are return series divided by degrees. For a
mixed term start at $j$, first reach the specified neighbor $i$
with probability $x$, then use the return series there and the
similarity of the transition and normalized adjacency matrices.
Also $1/A_i=z/(1-xz)$ and $1/A_j=x/(1-xz)$.
Applying $\widetilde Q$ once on each side bounds the tail from
$m$ by
\[
           \frac{2\rho^{m-2}}{1-\rho}
                  (r_i/d_i+r_j/d_j).
\]
Its sum over all edges is $o(R_2)$.

The finite-graph diagonal terms dominate those of the tree since
every walk projects with unchanged probability. The mixed entries
also dominate before the minus sign. For each $a$ their differences
satisfy
\[
 \sum_{ij\in E(G)}\frac{2}{\sqrt{d_i d_j}}
       \left((Q^a)_{ij}-(\widetilde Q^a)_{\tilde i\tilde j}\right)
          =E_{a+1}.
\]
Indeed summing both orientations closes each walk by its last
step. Closing at the chosen root in the tree keeps precisely the
walks reducing to the empty walk. Rerooting at the adjacent vertex
gives the same cover, so the two orientations give equal terms.
On edges meeting $W^c$ the sum through $a=m-1$ is $o(R_2)$ by the
visit estimate above. On the remaining edges multiply the sum
by at most $2m^{-3}$ and use $E_*\le mR_2$.
This proves \eqref{eq:mixerrors}.

\subsection*{The degree estimate and the vertices in $W$}

Fix a vertex $i$ and write $d=d_i$, $K=\deg_{\mathcal T} i$,
$a_i=\E K-1$ and $a_i^*=\sum_{j\sim i}t_{ij}^*-1$.
By Lemma~\ref{lem:tree} the generating polynomial of $K$ is
$\det(I+(z-1)M_i)$ for the star block $M_i$ of the inclusion
projection. Its eigenvalues are in $[0,1]$, with at least one
equal to one as $K\ge1$. Hence $K$ is distributed as one plus
$d-1$ independent Bernoulli variables, giving
$\Var K\le a_i-a_i^2/(d-1)$ by Cauchy--Schwarz.
At fixed $K$ the sum of squared branch sizes is at most
$(d-K+1)^2+K-1$, attained by concentrating all excess over
singleton sizes in one branch. By \eqref{eq:vertex},
\[
 C_{ii}\le F_d(a_i),\qquad
              F_d(a)=d^2-2(d-1)a+\frac{d-2}{d-1}a^2.
\]
With $x_j=f_{j\to i}$, $s=s_i$ and $W_i=\sum_{j\sim i}(x_j-s)^2$,
\begin{equation}\label{eq:mixastar}
       a_i^*=S_i-\frac{\sum_j x_j(1-x_j)}{A_i}
               =(d-1)s+W_i/A_i\in[0,S_i],
\end{equation}
where sums in this calculation run over neighbors. Since
$2\le-F_d'\le2d$ on $[0,d-1]$,
\begin{equation}\label{eq:mixFi}
 C_{ii}\le V_i+2d\sum_{j\sim i}h_{ij}-2\sum_{j\sim i}g_{ij},
                     \qquad V_i=F_d(a_i^*).
\end{equation}
For example, this follows using the secant slope between $a_i$
and $a_i^*$. By \eqref{eq:mixD} and \eqref{eq:mixerrors} the positive
errors divided by $D_i^*$ sum to $o(R_2)$.

For $i\in W$, the contribution to $b_i$ in \eqref{eq:vertex}
when the first sampled neighbor is joined to $i$ by a tree edge
is $a_i/d_i$. Indeed summing the number of choices in the other
branches over the $K$ tree edges gives $d_i(K-1)$. The contribution
summed over $W$ is at least $\sum_{i\in W}s_i-o(R_2)$ by
\eqref{eq:mixastar} and \eqref{eq:mixerrors}. These events are
disjoint from the events counted by \eqref{eq:onepath} for simple
cycles of lengths three through $m$ in $W$, since the prescribed
tree path to the first neighbor is then indirect. With no excluded
neighbors, that estimate gives a factor of at least
$\exp(-\sqrt{m\,m^{-16}})(1-m^{-2})^2$ times each walk probability,
since $d_i\ge m^3$. As $E_*\le mR_2$, we obtain
\begin{equation}\label{eq:mixpaths}
             \sum_{i\in W}b_i\ge\sum_{i\in W}s_i+E_*-o(R_2).
\end{equation}
Independently \eqref{eq:mixFi} gives
$\sum_{i\in W} b_i\ge2\sum_{i\in W}s_i-o(R_2)$. In fact
\eqref{eq:mixastar} gives
$V_i/d_i^2\le1-2s_i+O(s_i/d_i+s_i^2)$, and the errors sum to
$o(R_2)$ since $s_i\le2r_i$.
Take \eqref{eq:mixpaths} with weight $7/10$ and this last
bound with weight $3/10$. By \eqref{eq:mixD},
$(C_{ii}-D_i^*)/D_i^*\le(s_i-b_i)/(1-s_i)\le s_i-b_i+2s_i^2$.
Consequently
\begin{equation}\label{eq:mixW}
      \sum_{i\in W}\frac{C_{ii}-D_i^*}{D_i^*}
          \le -\frac3{10}\sum_{i\in W}s_i-\frac7{10}E_*+o(R_2).
\end{equation}

\begin{lemma}\label{lem:mixedbudget}
For the above $W$ and $m$ one has $U=O(Y)$. For any vertex
set $S$ of size $O(Y/m)$,
\[
                   \sum_{a=2}^m\sum_{i\in S}(P^a)_{ii}=o(Y).
\]
\end{lemma}

\begin{proof}
Use \eqref{eq:mixpaths} and $U\le E_*+O(R_2)$ for the first
assertion. The covering-tree part of the double sum is $O(|S|)$
by geometric decay. The nontrivial part rooted outside $W$ is
$o(R_2)$ by the visit estimate, and that rooted in $W$ is at most
$m|S|m^{-16}$.
\end{proof}

\subsection*{The vertices outside $W$}

We need a more precise comparison at small degrees. Use
$-F_d'\ge d-1+1/(d-1)$ on $[0,S_i]\subseteq[0,d/2]$ between
$(d-1)s$ and $a_i^*$ in \eqref{eq:mixastar}. Also
$D_i^*\ge d^2-d S_i+(S_i^2-\sum_j x_j^2)/2$ by keeping
terms up to pairs. Subtracting gives
\begin{align*}
 V_i-D_i^*
 &\le (-d^2+4d-2)s+\frac{(d-1)(d-4)}2s^2\\
 &\qquad+\left(\frac12-\frac{d-1+1/(d-1)}{A_i}\right)W_i .
\end{align*}
For $d=3$ the last coefficient is at most $-1/3$, giving
$s-s^2-W_i/3$. For $d=4$ it suffices to keep the linear term,
and for $d\ge5$ use $s\le1/2$. We obtain
\begin{equation}\label{eq:mixdegree}
 V_i-D_i^*\le
 \begin{cases}
  \sum_{j\sim i} x_j(1-x_j)/3 & d=3,\\
  -S_i/2 & d=4,\\
  -(3d-11)S_i/4 & d\ge5 .
 \end{cases}
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:mixed}]
Apply Lemma~\ref{lem:anchormixed} using Lemma~\ref{lem:mixedbudget}.
With $R$ the complement of $O(Y/m)$ anchors, the two determinant
bounds there and \eqref{eq:mixT} imply
\begin{align}
 \log\I(Z)&\le -B+O(R_2)+\tfrac23 E_*+o(Y),\label{eq:mixcrude}\\
 \log\I(Z)&\le \sum_i\frac{C_{ii}-D_i^*}{D_i^*}
       -\sum_{\substack{ij\in E(G)\\i,j\in R}}
           \frac{c_{ij}^2}{C_{ii}C_{jj}}+\tfrac23 E_*+o(Y).
                                                        \label{eq:mixsharp}
\end{align}
Indeed in the second inequality combine the logarithms on $R$
and use $\log t\le t-1$. All contributions inserted or removed
on the diagonal at anchors cost $O(Y/m)$ after this linearization
by \eqref{eq:mixD} and $C_{ii}\le d_i^2$.

Use \eqref{eq:mixW} on $W$, and \eqref{eq:mixFi} and
\eqref{eq:mixdegree} elsewhere. We show that the resulting diagonal
terms associated with each edge off the anchors, together with its
quadratic term in \eqref{eq:mixsharp}, give an upper bound of
$-c_0/(d_i d_j)$ for some absolute $c_0>0$, up to errors summing
to $o(Y)$. The only possible positive diagonal contribution is at
a vertex of degree three.

First let $i,j$ lie outside $W$ and off the anchors. If both degrees
are at least four, either endpoint alone saves at least
$1/(8d_i d_j)$ by \eqref{eq:mixdegree}, \eqref{eq:mixD} and
$f_{j\to i}\ge1/d_j$. Now let $d_i=3$ and write $d=d_j$.
Assign half the quadratic saving at this edge to each end. At $i$
we have $V_i\le D_i^*+1/4\le (19/18)D_i^*$ since $D_i^*\ge9/2$.
Also, for $x=f_{j\to i}$ and $z=f_{i\to j}$,
\[
 3-2t^*_{ij}=1+2(1-x)(1-z)/(1-xz)\ge5/3
\]
by $x,z\le1/2$. Thus $c_{ij}\ge5/3-2g_{ij}$ by \eqref{eq:theta},
so $c_{ij}^2\ge25/9-(20/3)g_{ij}$. Since $C_{jj}\le d^2$,
\eqref{eq:mixFi} now gives
\[
 \frac{c_{ij}^2}{2C_{ii}C_{jj}}\ge
    \frac1{D_i^*d^2}\left(\frac{25}{19}-\frac{60}{19}g_{ij}
                                     -O\left(\sum_{k\sim i}h_{ik}\right)\right).
\]
For the denominator use $C_{ii}/D_i^*\le19/18+O(\sum_{k\sim i}h_{ik})$
and the bounded derivative of the reciprocal on $[19/18,\infty)$.
The error sums to $o(R_2)$ by \eqref{eq:mixerrors}, since these
vertices have degree three. The loss from $g_{ij}$ is covered by
the negative term in \eqref{eq:mixFi} since $60/(19d^2)<2$.

Multiply the comparison at $i$ by $D_i^*d^2$. Its positive cost
from \eqref{eq:mixdegree} is at most
$d^2 x(1-x)/3\le\min(d^2/12,2d/3)$. In these units the half-edge
saving is at least $25/19$ after the above corrections, sufficient
strictly if $d=3$. If $d\ge4$, add the saving from $z$ at the
opposite vertex $j$. By $z\ge1/3$ and \eqref{eq:mixdegree} this
saves at least
\[
 \frac{D_i^* d^2}{3D_j^*}
 \begin{cases}
     1/2 & d=4,\\
     (3d-11)/4 & d\ge5
 \end{cases}
 \ \ge\
 \begin{cases}
     3/4 & d=4,\\
     (9d-33)/8 & d\ge5 .
 \end{cases}
\]
Adding $25/19$ beats $d^2/12$ for $d=4,5,6$ and beats $2d/3$
for $d\ge7$ by a margin growing at least linearly in $d$.
Since $D_i^*\le9$, the required uniform saving follows.
No diagonal summand or half of a quadratic term has been used twice.

An endpoint $j\in W$ saves $(3/10) f_{i\to j}/d_j\ge
(3/10)/(d_i d_j)$ by \eqref{eq:mixW}. The only possible cost
at the opposite endpoint is again at $d_i=3$. In this case
$f_{j\to i}\le1/A_j\le1/(d_j(1-2m^{-16}))$, so the cost is at most
\[
              \frac{f_{j\to i}}{3 D_i^*}
                       \le\frac{2+o(1)}{9 d_i d_j} .
\]
This leaves a uniform positive margin also on such edges.

Finally the reciprocal degree products over edges meeting anchors
sum to at most $\sum_{i\notin R}r_i=o(Y)$. Each positive cost at
a degree-three end of such an edge is at most a constant times that
product by $f_{j\to i}\le2/d_j$. As the products sum to $R_2/2$
over all edges, \eqref{eq:mixsharp} now yields
\[
          \log\I(Z)\le -c_1R_2-E_*/30+o(Y)
\]
for an absolute $c_1>0$, using $7/10-2/3=1/30$.
Take a convex combination with a sufficiently small fixed weight
on \eqref{eq:mixcrude}. This gives $\log\I(Z)\le-cY$ eventually,
as desired.
\end{proof}

\section{Varying the weights at a maximum}\label{sec:vor}

We now allow arbitrary positive weights and vary them continuously.
Combine parallel edges. By a local maximum we mean one relative to
connected graphs on a fixed labeled vertex set, allowing zero weights
to become positive. For complete support this is just a local maximum
in the positive orthant. In this section $L$ and $C$ denote the
full Laplacians unless a bar indicates the principal block with
one fixed vertex, called ground, removed. Recall from
Theorem~\ref{thm:theta} that $c_{ij}=-C_{ij}$ for $i\ne j$, and
write $C^+$ for the inverse of $C$ on the zero-sum subspace
$\mathbf1^\perp$, extended by zero on constants. Put $h=n-1$.

\begin{theorem}\label{thm:vor}
For $n\ge3$ no positive weighting of the complete graph locally
maximizes $\I(Z)$. More generally, suppose a graph with no cut
vertex locally maximizes $\I(Z)$ and has a missing pair $ij$
with $c_{ij}>0$. Then some missing pair $kl$ satisfies
\[
                     (LC^+L)_{kl}<0 ,
\]
and $\bar L^{-1/2}\bar C\bar L^{-1/2}$ has at least three
distinct eigenvalues.
\end{theorem}

By \eqref{eq:theta}, $c_{ij}>0$ on a missing pair if there are
three internally vertex-disjoint paths between its endpoints.
Their union extends to a spanning theta with trees attached
by adjoining new vertices one at a time. The missing pair in
the conclusion need not coincide with the one in the hypothesis.

\subsection*{A fixed lattice and a moving cell}

Delete the ground coordinate on $Z$ to get $\bar Z$. For
$\Lambda=2\bar L^{1/2}\mathbb Z^h$ let $V$ be the cell of points
whose distance to $0$ does not exceed their distance to any
other lattice point. Then
\[
 V=\bar L^{-1/2}\bar Z,\qquad
             \Sigma=\Cov U_V=\bar L^{-1/2}\bar C\bar L^{-1/2}/3 .
\]
Indeed for $k\in\mathbb Z^h$ the support of $\bar Z$ in direction
$k$ is $\sum_e w_e|k^\top\bar b_e|\le k^\top\bar L k$ by
integrality, where $\bar b_e$ deletes the ground entry.
This proves containment, and both volumes are $2^h\sqrt\tau$ by
the tile formula and the lattice covolume. Here the lattice
translates of $V$ tile up to ties on a null set, by choosing
nearest points.

Keep $\Lambda$ fixed and let $S(M)$ be the covariance of its cell
$V_M$ in the norm squared $x^\top M x$, for positive definite
symmetric $M$ near $I$. Put $\bar L_M=\bar L^{1/2}M\bar L^{1/2}$.
There is a unique signed weight vector on all pairs with grounded
Laplacian $\bar L_M$, by taking negatives of off-diagonal entries
and using row sums for edges to ground. Whenever these weights are
nonnegative, the same support and volume argument gives
\[
                  V_M=\bar L^{1/2}\bar L_M^{-1}\bar Z_M
\]
for the associated zonotope. In particular our objective is
$12^h\det S(M)/|V|^2$. For complete support every $M$ near $I$
is allowed, and $S$ is smooth by the polynomial formula
\eqref{eq:theta} for $\tau C$.

We give the variation argument in full. For background on the
variation of the mean squared distance, see the facet form
$\Phi_\Lambda$ in Graham~\cite[Section~2]{Graham} and the account
of Deeb's second variation there in Section~1.3. Our objective
uses the determinant of the covariance. The extra term from
differentiating this determinant will matter.

Let $F(M)$ be the average over a fixed bounded fundamental
domain of $\min_{\ell\in\Lambda}(x-\ell)^\top M(x-\ell)$.
Away from ties differentiation and translation of the minimizing
regions give
\[
      DF(M)[A]=\tr(S(M)A),\qquad F(M)=\tr(M S(M)).
\]
Only finitely many sites matter locally, so bounded convergence
justifies the derivative. Each cell is centrally symmetric.
For the trace inner product on symmetric matrices set
$\Psi=-DS(I)$. This operator is self-adjoint and $\Psi I=0$
by scale invariance of the cell. For each facet $D$ of $V$ write
$\nu$ for its outward unit normal, $r$ for its distance from zero
and $y=x-r\nu$ on $D$. We have
\begin{equation}\label{eq:facet}
 \langle A,\Psi A\rangle=\frac{2}{|V|}\sum_D
                   r\int_D(\nu^\top A y)^2\,dS_x .
\end{equation}
Indeed the neighboring site is $2r\nu$. Reflection through
$r\nu$ interchanges the two sites and preserves $\Lambda$, so
$D$ is symmetric in $y$. At $M=I+tA$ the bisector equation is
$\nu^\top M(x-r\nu)=0$, giving normal speed $-\nu^\top A y$.
Integrate $x^\top A x$ times this speed. By symmetry only the
cross term $2r\nu^\top A y$ in $x^\top A x$ contributes.
This gives \eqref{eq:facet} with the stated sign.

For clarity, all nearby cells lie in a fixed ball by equivalence
of the norms and boundedness of a fundamental domain. Hence only
finitely many bisectors are involved. Their motions in the ball
are $O(|t|)$. Strips of this thickness for two distinct planes
intersect in volume $O(t^2)$, or are disjoint for small $t$ in
the parallel case. Outside these overlaps one integrates in the
normal direction over each displaced face. Equivalently, divide
each strip integral by $t$ and use bounded convergence along the
original plane, ignoring intersections of planes of surface
measure zero. Bisectors touching only lower-dimensional faces
then contribute zero. The argument applies entrywise to $xx^\top$,
with uniform first-order error by the same strips, and gives the
derivative also at incomplete support. Self-adjointness follows
as well by using the cross term of $x^\top B x$ for a second test
matrix $B$.

Thus $\Psi$ is positive semidefinite. A vector in its kernel
is a symmetric matrix having every facet normal as eigenvector.
If there is no cut vertex, all singleton cuts give facets since
their complements are connected. Their normals are parallel to
$u_i=\bar L^{1/2}e_i$ for ungrounded indices and
$u_o=-\sum_{i\ne o}u_i$ for the ground $o$. They span the space
and $u_i^\top u_j=L_{ij}$, so along each edge their eigenvalues
coincide. By connectivity the kernel is precisely the scalars.

\subsection*{The sign at a missing edge}

The direction $A=-\Sigma^{-1}$ in the metric changes the grounded
Laplacian by $-3\bar L\bar C^{-1}\bar L$. This is the grounded
block of $-3LC^+L$, since solving $Cp=b$ for a zero-sum vector
$b$ with one potential pinned gives the same potential differences
as $C^+b$; thus each missing-weight derivative along this direction
is $+3(LC^+L)_{kl}$. The derivative of $\log\I$ along this direction is
\[
              \langle\Sigma^{-1},\Psi(\Sigma^{-1})\rangle .
\]
It is strictly positive unless $\Sigma$ is scalar, assuming no
cut vertex. Hence at a local maximum either $\Sigma$ is scalar
or this direction decreases some zero edge weight, giving the
strict negative entry in the statement. Scalar $\Sigma$ would
make $C$ proportional to $L$, impossible when a missing pair has
positive covariance conductance. If $\Sigma$ has just two distinct
eigenvalues, its inverse is $\alpha I-\beta\Sigma$ with $\beta>0$.
Then the change of the full Laplacian is $-\alpha L+\beta C/3$,
which increases or preserves every zero weight. This proves
the second assertion of Theorem~\ref{thm:vor}.

\subsection*{The second variation on complete support}

Suppose the support is complete and we have a local maximum.
Then $\Sigma=cI$ for some $c>0$. Since $\tr(M DS(M)[A])=0$ by the two formulas
for $F$, differentiation once more yields
\[
 D^2(\log\det S)(I)[A,A]
       =c^{-1}\langle A,\Psi A\rangle-c^{-2}\|\Psi A\|_{\rm F}^2 .
\]
Testing eigenvectors, every eigenvalue of $\Psi$ on traceless
matrices must therefore be at least $c$. In particular for
any unit vector $u$, subtracting the scalar part of $uu^\top$ gives
\begin{equation}\label{eq:vorlower}
              \langle uu^\top,\Psi(uu^\top)\rangle\ge c(1-1/h).
\end{equation}

Integrate the divergence of $u(u^\top x)^3$ over $V$. The facet
symmetries and \eqref{eq:facet} give
\begin{equation}\label{eq:vordiv}
 3c=\frac1{|V|}\sum_D r^3 |D|(u^\top\nu)^4
             +\frac32\langle uu^\top,\Psi(uu^\top)\rangle ,
\end{equation}
where $|D|$ denotes facet area. Choose a vertex $i$ with
$\E\deg_{\mathcal T} i\le2h/n$ by the tree degree sum, taking
the ground different from $i$ from the outset. Put $u=u_i/\sqrt{d_i}$
and $z_A=w(i,A)/d_i$ for the components $A$ of $\mathcal T-i$.
We claim
\begin{equation}\label{eq:vormoments}
 3c=d_i\,\E\sum_A z_A^2,\qquad
 \frac1{|V|}\sum_D r^3 |D|(u^\top\nu)^4=d_i\,\E\sum_A z_A^3 .
\end{equation}
The first formula is \eqref{eq:vertex}. For the second, opposite
facets correspond to nontrivial unordered cuts. Indeed the
generators perpendicular to an exposing covector before the
map $\bar L^{-1/2}$ have rank $n-2$ precisely when the equal-level
edges have two components, with ground potential zero. Let $k$
indicate the side excluding ground, $g=k^\top\bar L k$ its
capacity and $\tau_1,\tau_2$ the tree sums of the two sides, one
on singletons. Then
\[
 \nu=\pm\bar L^{1/2}k/\sqrt g,\qquad r=\sqrt g,\qquad
                 2r |D|/|V|=g\tau_1\tau_2/\tau .
\]
For the last identity append one segment with half-generator
$\bar L^{-1/2}\bar b_e$ for a crossing edge $e$ to the translated
facet. Its half-length in the normal direction is $1/\sqrt g$.
The resulting body has volume $2^h\tau_1\tau_2/\sqrt\tau$ by
the tree formula with this one crossing edge of weight one.

If $A$ is the side away from $i$, then
$|u^\top\nu|=w(i,A)/\sqrt{g d_i}$.
The pair of facets thus contributes
$\tau_1\tau_2 w(i,A)^4/(\tau d_i^2)$ to the second left side in
\eqref{eq:vormoments}. The event that $A$ is one component of
$\mathcal T-i$ has probability $\tau_1\tau_2 w(i,A)/\tau$ by
joining the two internal trees with an edge from $i$. This
proves the second identity.

Finally, $\sum_A z_A=1$, so Cauchy--Schwarz and Jensen give
\[
 \frac{\E\sum_A z_A^3}{\E\sum_A z_A^2}
 \ge \E\sum_A z_A^2\ge \E(1/\deg_{\mathcal T}i)
 > 1/\E\deg_{\mathcal T}i \ge\frac{h+1}{2h}.
\]
The degree is nonconstant since both a star about $i$ and a tree
with $i$ a leaf have positive probability. Substitution in
\eqref{eq:vordiv} using \eqref{eq:vormoments} contradicts
\eqref{eq:vorlower}, proving Theorem~\ref{thm:vor}.

\appendix
\section{An entropy estimate for the triangle reduction}\label{sec:entropy}

\begin{theorem}\label{thm:entropy}
For every origin-symmetric convex body $K$ of dimension $m\ge1$,
\[
                            \log\I(K)<.057m .
\]
\end{theorem}

We give an analytic bound sufficient for the application to
Theorem~\ref{thm:collapse}. We follow the Gaussian transport
method of Kipp and Milman~\cite{KM}, including the quadratic
test and the combination of the logarithm and the Jacobian
suggested in their Section~5. They report stronger numerical
estimates there. We give the choice of position and the scalar
inequality used here explicitly.

Write $h(\mu)$ for differential entropy and set
\[
 \Phi(\mu)=m\log12+\log\det\Cov(\mu)-2h(\mu).
\]
This is invariant under invertible linear maps and equals
$\log\I(K)$ for the uniform law of $K$. First treat even probability
densities $e^{-V}$ with smooth potential satisfying
$\alpha I\preceq D^2V\preceq\beta I$ for some $0<\alpha\le\beta<\infty$.
Use standard Gaussian measure $\gamma$ as source, with density
$\rho$, expectation $\E$ and variable $\xi$. Let $T=\nabla\phi$
be the Brenier map to the target and put
\[
 J=DT,\qquad B=\E J,\qquad C=\E TT^\top .
\]
We use the transport facts in \cite[Section~2]{KM}. The optimal
coupling is unique, $T$ is a smooth diffeomorphism, and
$\beta^{-1/2}I\preceq J\preceq\alpha^{-1/2}I$ by the two directions
of the contraction theorem. Uniqueness gives odd $T$ and even $J$.
Integration by parts gives $\E T\xi^\top=B$, so $B\xi$ is the
linear projection of $T$ in Gaussian $L^2$ and $C\succeq B^2$.

\subsection*{The quadratic test}

Put
\[
 a=33/80,\qquad b=1/\sqrt5,\qquad \tau=1/16,\qquad
 X=-\log J,\quad Z=J-I,\quad P=aX-bZ .
\]
We claim, using squared norms summed over all entries, that
\begin{equation}\label{eq:enttest}
 \E\|\nabla P\|^2\le \E\tr f(J),\qquad
                     f(y)=a^2+aby+b^2y^2/3 .
\end{equation}
The transport identity \cite[Lemma~2.2]{KM} is
\[
 \rho^{-1}\operatorname{div}(\rho J^{-1}\nabla J_{ij})
    =\tr(J^{-1}\partial_i J J^{-1}\partial_j J)
         -\delta_{ij}+(J D^2V(T)J)_{ij}.
\]
Test against $f(J)_{ij}$, sum and integrate by parts.
These integrations are valid as in \cite[Appendix~A.1]{KM}.
Indeed the trace test there gives $\E\|\nabla J\|^2<\infty$.
Both $J$ and its inverse are bounded, so for our polynomial
test the gradient terms are integrable, and the contribution
from differentiating a cutoff of gradient $O(1/R)$ tends to zero
by Cauchy--Schwarz as its radius $R$ tends to infinity.

At each point diagonalize $J$ in fixed orthonormal coordinates,
with eigenvalues $\lambda_i$. Write $\Theta_{ijk}=\partial_k J_{ij}$,
symmetric in its three indices. In a sum over $i,j,k$ use
$x,y,z$ for $\lambda_i,\lambda_j,\lambda_k$, and square brackets
for divided differences, extended by continuity. Dropping the
nonnegative target curvature term gives, with $g(y)=y f(y)$,
\[
 \E\tr f(J)\ \ge\
 \E\sum_{ijk}\left(\frac{f(x)}{yz}+\frac{f[x,y]}z\right)\Theta_{ijk}^2
     =\E\sum_{ijk}\frac{g[x,y]}{yz}\Theta_{ijk}^2 .
\]
Here the derivative of the matrix function in entry $ij$ multiplies
the entry of the increment by $f[x,y]$, by the product rule.
Replacing the final denominator $yz$ by $xy$ decreases the sum,
since the difference averaged under $i\leftrightarrow k$ has
coefficient $(x-z)^2g[x,y,z]/(2xyz)\ge0$ by convexity of $g$.
Now $g'(y)=(a+by)^2$. For $p(y)=-a\log y-b(y-1)$, Cauchy--Schwarz
on the interval between $x$ and $y$ gives
\[
                  p[x,y]^2\le g[x,y]/(xy),
\]
using the average of $t^{-2}$ there. The same matrix derivative
formula applies to $p$, by differentiating the integral
$\log J=\int_0^\infty((1+t)^{-1}I-(J+tI)^{-1})\,dt$.
Since $P=p(J)$ this proves \eqref{eq:enttest}.

\subsection*{Choice of position}

We can arrange $\E P=\tau I$ by a positive definite symmetric
linear change of the target, solving for the transport anew.
To prove this, interpolate the target potential by
$(1-t)|y|^2/2+tV(y)$ for $0\le t\le1$ and normalize to obtain
$\mu_t$. For $A$ positive definite symmetric, form
$\E p(J)-\tau I$ for the transport to $A_\#\mu_t$.

This map of $(A,t)$ is continuous. On parameter compacts the target
Hessian bounds are uniform, and target densities vary continuously
with a common Gaussian upper bound. For a convergent parameter
sequence the transports converge locally uniformly, since they
are uniformly Lipschitz, vanish at zero, and every subsequential
limit is a convex gradient giving the limiting transport, hence
unique. The trace test bounds $\E\|\nabla J\|^2$ uniformly there
by the uniform bounds on $J$. Thus the Jacobians are precompact in
Gaussian $L^2$, since truncation at Hermite degree $N$ costs at most
$\E\|\nabla J\|^2/(N+1)$ in squared norm. Distributional
differentiation identifies each limit. This gives the asserted
continuity since the eigenvalues stay in a compact subinterval
of $(0,\infty)$.

At a zero put $s=\tau/(a+b)$. Since $-\log y\ge1-y$,
\[
 B\succeq(1-s)I,\qquad A\Cov(\mu_t) A=C\succeq B^2 .
\]
Thus $A$ is bounded below uniformly. Also
\[
 a\big(h(\gamma)-h(\mu_t)-\log\det A\big)
         =a\E\tr X=m\tau+b\tr(B-I)
\]
by change of variables. The entropies of $\mu_t$ are bounded
by the uniform quadratic potential bounds, so $\det A$ is bounded
above. All zeros therefore stay in a common compact subset of
the positive definite cone. At $t=0$ we have $J=A$ and the
equation $p(A)=\tau I$ has a unique scalar solution with invertible
derivative since $p'<0$. Brouwer degree on a bounded open
neighborhood of the compact set of zeros with closure inside
the cone is thus nonzero at zero and remains so throughout
the homotopy. This proves the assertion.

\subsection*{Covariance and entropy}

Use this position and denote the transformed target by $\mu$.
Since $P$ is even, the Gaussian Poincar\'e inequality on degrees
at least two and \eqref{eq:enttest} give
\[
                   2\E\tr P^2\le2m\tau^2+\E\tr f(J).
\]
Since $T-B\xi$ has Hermite degrees at least three,
\[
 \tr C\le\tr B^2+\tfrac13\E\tr(J-B)^2
       =m+2\E\tr Z+\tfrac13\E\tr Z^2+\tfrac23\tr(B-I)^2 .
\]
Both degree estimates use the identity that the squared Gaussian
$L^2$ gradient norm is the sum of squared Hermite norms multiplied
by their degrees, by integration by parts. Now
\[
 \tr(C-I)-\log\det C\ge \tfrac23\tr(B-I)^2-\tfrac23 m s^2 .
\]
Indeed pair the ordered eigenvalues $v$ of $B$ with those of $C$,
which are at least $v^2$. For $v\ge1$ the corresponding loss on
the left is at least $v^2-1-2\log v\ge(v-1)^2$, and for $v<1$
use $1-v\le s$ and nonnegativity.

It remains to check a scalar inequality. Write $x=-\log y$,
$z=y-1$ and put
\[
 d=\frac{b(a+2b/3)}{a+b},\qquad A=2+ad,\quad U=2a^2,\quad W=4ab.
\]
Since $5b^2=1$, expansion gives
\begin{align*}
 2(x+z)+z^2/3+f(y)-2p(y)^2
               &= f(1)-d p(y)-\mathcal E(x),\\
 \mathcal E(x)&=Ux^2-Wxz-A(x+z)\ge0 .
\end{align*}
For the sign at $x=-t\le0$, the constant and linear coefficients
in $t$ vanish. The quadratic coefficient is $U+W-A/2$, and the
coefficients of degrees $j\ge3$ are $(jW-A)/j!$, all positive.
For $x\ge0$ write
\[
             e^x\mathcal E(x)=(Ux^2+(W-A)x+A)e^x-Wx-A .
\]
The coefficients in degrees zero and one vanish. For $j\ge2$
the coefficient is $(j(j-1)U+jW-(j-1)A)/j!$. Its numerator is
positive and increasing for $j\ge4$. The coefficients in degrees
two, three and four exceed $.0017,-.0084,.023$ respectively.
The quadratic $.0017-.0084x+.023x^2$ has negative discriminant.
These comparisons follow by using $.4472135<b<.4472137$,
verified by squaring.

\begin{proof}[Proof of Theorem~\ref{thm:entropy}]
Change of variables gives
$\Phi(\mu)=m\log(6/(\pi e))+2\E\tr X+\log\det C$.
Apply the preceding bounds and the scalar inequality on the
eigenvalues of $J$. Since $\E P=\tau I$, we get
\[
 \frac{\Phi(\mu)}m
 \le \log\frac6{\pi e}+f(1)-d\tau+2\tau^2+\tfrac23s^2<.057 .
\]
Indeed $f(1)<.42131$, $d>.369$, $s<.07271$ and
$\log(6/(\pi e))<-.3529$, the last by $\pi>3.14159$ and the
Taylor sum for $e^{.6471}$ through degree six.

The constant before the strict inequality is independent of
the target. To pass to the uniform density of $K$, convolve it
with the Gaussian density of covariance $\epsilon I$, multiply by
$e^{-\epsilon|y|^2/2}$ and renormalize. The resulting even density
has smooth potential with Hessian between $\epsilon I$ and
$(\epsilon+\epsilon^{-1})I$ by log concavity of the convolution
and differentiation of the Gaussian kernel, as in
\cite[Appendix~A.2]{KM}. These densities converge almost everywhere
as $\epsilon\downarrow0$, are uniformly bounded for small $\epsilon$
and have a common Gaussian tail bound outside a fixed ball.
Thus covariance and entropy converge by dominated convergence,
using $|t\log t|\le C_1\sqrt t$ for bounded nonnegative $t$.
By linear invariance the bound holds before the change of position
for each approximating density, hence also in the limit.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.


\begin{thebibliography}{9}
\raggedright
\bibitem{Companion}
D.~Goel,
\emph{Small Two-Step Returns Force Graphical Zonotopes of Simple
Unweighted Graphs Strictly Below the Cube's Isotropic Constant
Without a Spectral Gap Assumption},
\href{https://doi.org/10.5281/zenodo.25694195}{doi:10.5281/zenodo.25694195} (2026).
\bibitem{FMS}
M.~Fradelizi and F.~Mar\'in Sola,
\emph{Entropy, slicing problem and functional Mahler's conjecture},
\href{https://arxiv.org/abs/2406.07406}{arXiv:2406.07406}.
\bibitem{Graham}
P.~Graham, \emph{$E_6$, $E_7$, their duals and $\Lambda_{23}$
are locally optimal lattice quantizers},
\href{https://hexagonmath.org/pdf/2612.00937v1}{Hexagon:2612.00937v1}.
\bibitem{KM}
C.~Kipp and E.~Milman, \emph{A simple proof of the Slicing Theorem
via Gaussian transport},
\href{https://arxiv.org/abs/2611.41211v1}{arXiv:2611.41211v1}.
\bibitem{Post}
A.~Postnikov, \emph{Permutohedra, associahedra, and beyond},
\href{https://arxiv.org/abs/math/0507163v1}{arXiv:math/0507163v1}.
\end{thebibliography}
\end{document}